\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr,titlesec}
\definecolor{navy}{HTML}{16486F}
\definecolor{sea}{HTML}{126664}
\usepackage[colorlinks,linkcolor=navy,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Zikang Dong},pdftitle={Large values and joint deviations in the divisor and circle problems}}
\titleformat{\section}{\large\bfseries\color{navy}}{\thesection}{0.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{navy}}{\thesubsection}{0.6em}{}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\D}{\mathrm D}
\newcommand{\C}{\mathrm C}
\newcommand{\sg}{\varepsilon}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\diff}{\,\mathrm d}
\newcommand{\sfq}{\mathcal S}

\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Var}{Var}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{navy} Large values and joint deviations in the\\[4pt] divisor and circle problems\par}
\vspace{8pt}
{\large\bfseries Zikang Dong\par}
\vspace{3pt}
{\small School of Mathematical Sciences, Soochow University, Suzhou, China\par}
{\small\href{mailto:zikangdong@gmail.com}{\texttt{zikangdong@gmail.com}}\par}
\end{center}
\begin{abstract}
We study joint large deviations of the normalized errors in the Dirichlet divisor and Gauss circle problems on $[T^2,(T+H)^2]$, where $(\log T)^{4+\eta}\le H\le T$. For $M\to\infty$ with $M\le c\log_2 H$, the leading logarithmic rates add for all four pairs of signs. The first interaction occurs on the scale $M(\log M)^{-3\cdot2^{4/3}/8}$. We prove $\Psi(1,1)>0.6507$ and $\Psi(1,-1)>0.0757$. For either tail of the circle error $P$, the ratio of the joint probability to the product of the marginal probabilities tends to infinity for a positive deviation of $\Delta$ and to zero for a negative one. We obtain the logarithmic correction to the finite rate for each marginal and for $\Delta>0$, $P<0$. We also give a quantitative remainder when both errors are negative. At the conjectured maximal scales we give separate lower bounds of $0.593247$ and $2.311848$ for the normalized upper extremes of $\Delta$ and $-P$, with measure estimates. Finally, we give a lower bound for simultaneous oscillations of either sign on the Corr\'adi--K\'atai scale.
\end{abstract}
\tableofcontents
\clearpage
\section{Results and comparison with earlier work}\label{sec:results}
How often do the error terms in the divisor and circle problems attain large values at the same point? Their Vorono\"i expansions share infinitely many frequencies. Theorem~\ref{th:ld} shows that the leading logarithmic rates add. At the next scale, conditioning on either tail of the circle error makes a large positive divisor error more likely and a large negative one less likely. Theorem~\ref{th:sharp} concerns the two extremes separately at a greater height.

Write $d(n)=\sum_{a\mid n}1$ and $r(n)=\#\{(a,b)\in\Z^2:a^2+b^2=n\}$. With both sums starting at $1$, put
\[
 \Delta(x)=\sum_{n\le x}d(n)-x(\log x+2\gamma-1),\qquad
 P(x)=\sum_{n\le x}r(n)-\pi x .
\]
We use natural logarithms and write $\log_j$ for the $j$-fold iterate. Throughout,
\[
 F_\D(x)=x^{-1/4}\Delta(x),\qquad F_\C(x)=-x^{-1/4}P(x).
\]
The sign in $F_\C$ ensures that the two large values in Lamzouri's theorem are both positive. Set
\[
 s_0=2^{4/3},\quad z_\D=s_0,\quad z_\C=s_0/2,\quad
 a_i=\tfrac34(z_i-1),\qquad V_i(u)=u^{1/4}(\log u)^{a_i}
 \quad(i=\D,\C).
\]
\subsection{Large values of each error term}
Lamzouri \cite[Theorem~1.1]{L26} proved $F_i(x)=\Omega_+(V_i(\log x))$ for each $i$, removing the loss in $\log_3 x$ in earlier estimates, including \cite{Sound}, and specifying the sign. Theorem~1.1(i) of Karak and Mahatab \cite{KM} recovers these bounds over $\mathbb Q$ and $\mathbb Q(\ii)$. We retain the powers predicted in \cite{L25} and give explicit constants and a lower bound for the measure of each set of large values.

\begin{theorem}\label{th:sharp}
Let $c_\D^*=0.593247$, $c_\C^*=2.311848$ and $\delta=10^{-5}$. There are absolute constants $A>0$ and $b_0$ such that for $i=\D,\C$ and $b_0\le b\le\log X$,
\begin{equation}\label{eq:main}
 \begin{split}
  \meas\{x\in[X\ee^{-b},X]:F_i(x)>c_i^* V_i(b)\}
  &\ge A X V_i(b)^4\ee^{-(1-\delta)b}\\
  &\ge X\ee^{-b}.
 \end{split}
\end{equation}
In particular,
\[
 \limsup_{x\to\infty}\frac{\Delta(x)}{x^{1/4}V_\D(\log x)}\ge 0.593247,\qquad
 \liminf_{x\to\infty}\frac{P(x)}{x^{1/4}V_\C(\log x)}\le -2.311848 .
\]
\end{theorem}

For fixed $0<\theta<1$, take $b=(1-\theta)\log X$. The set in \eqref{eq:main} then lies in $[X^\theta,X]$ and has measure
\[
 \gg_\theta X^{\theta+\delta(1-\theta)}\log X\,(\log_2 X)^{4a_i}
\]
at height $(c_i^*(1-\theta)^{1/4}+o(1))V_i(\log X)$. The two sets may be different. The theorem does not localize these extremes to every prescribed dyadic interval.

\subsection{Joint deviations on prescribed intervals}
Heath-Brown \cite{HB} studied the limiting distribution of the normalized divisor error. Lau \cite[Theorems~1 and~2]{Lau} estimated the tails of the limiting distributions for both problems. Lamzouri \cite[Theorems~1.3 and~1.6]{L25} obtained two-sided bounds for the marginal tails on $[X,2X]$. We determine the leading constants in the logarithms of these probabilities in the range below and allow both inequalities to be imposed at the same point.

For results on a prescribed interval let $\eta>0$ be fixed and put
\begin{equation}\label{eq:window}
 (\log T)^{4+\eta}\le H\le T,\quad
 I=[T^2,(T+H)^2],\quad L=\log_2 H,\quad
 \PP_I(A)=\frac{\meas(A\cap I)}{|I|}.
\end{equation}
Fix signs $\sg_i=\pm1$ and thresholds $v_i>0$ for $i=\D,\C$. For any nonempty $J\subseteq\{\D,\C\}$ put
\[
 p_J(M)=\PP_I\{x:\sg_i F_i(x)>v_i V_i(M)\text{ for all }i\in J\}.
\]
We write $p_\D,p_\C,p_{\D\C}$ for the two marginal probabilities and the joint probability. In the next two theorems $T,M\to\infty$. The constants $D_i^\pm>0$ and the function $\Psi$ are defined by \eqref{eq:D} and \eqref{eq:Psi}. Set
\[
 q=q(M)=\frac{V_\C(M)}{V_\D(M)}=(\log M)^{-3s_0/8},\qquad
 \lambda_i^*=\sg_i\left(\frac{3v_i}{4D_i^{\sg_i}}\right)^3 .
\]

\begin{theorem}\label{th:ld}
For fixed $\eta$, signs and thresholds there is a constant $c>0$ such that, as $T,M\to\infty$ with $M\le cL$, we have for every nonempty $J\subseteq\{\D,\C\}$
\begin{equation}\label{eq:ld}
 \log p_J(M)=-\left(\frac{27}{256}\sum_{i\in J}
                \frac{v_i^4}{(D_i^{\sg_i})^3}+o(1)\right)M .
\end{equation}
In the same range, writing $\lambda^*=(\lambda_\D^*,\lambda_\C^*)$, we have
\begin{equation}\label{eq:ratioLD}
 \log\frac{p_{\D\C}(M)}{p_\D(M)p_\C(M)}
   = Mq\,\Psi(\lambda^*)+o(Mq).
\end{equation}
The interaction coefficient satisfies
\[
 \Psi(1,1)>0.6507,\qquad \Psi(1,-1)>0.0757,\qquad
 \Psi(\lambda^*)=\lambda_\D^*|\lambda_\C^*|^{1/3}\Psi(1,\sg_\C).
\]
Consequently, for either choice of $\sg_\C$,
\begin{equation}\label{eq:ratioSign}
 \frac{p_{\D\C}(M)}{p_\D(M)p_\C(M)}
 \longrightarrow
 \begin{cases}
  +\infty & \text{if }\sg_\D=+1,\\
  0 & \text{if }\sg_\D=-1 .
 \end{cases}
\end{equation}

There is also a refinement in terms of the finite rate function $I_{J,M}$ of \eqref{eq:finiteI}, with the common cutoff $N=\lfloor\ee^{A_0M}\rfloor$ chosen in Section~\ref{sec:transfer}. For either sign of each marginal, and for the joint event with $\sg_\D=\sg_\C=+1$, we have
\begin{equation}\label{eq:refined}
 \log p_J(M)=-M I_{J,M}(v_J)-\frac{|J|}{2}\log M+O(1).
\end{equation}
For $J=\{\D,\C\}$ and all four pairs of signs, we have
\begin{equation}\label{eq:allsigns}
 \begin{aligned}
  \log p_J(M)&=-M I_{J,M}(v_J)+o\!\left(M/V_\D(M)^2\right),\\
  p_J(M)&\ll M^{-1}\exp\{-M I_{J,M}(v_J)\}.
 \end{aligned}
\end{equation}
For $J=\{\D,\C\}$ and $(\sg_\D,\sg_\C)=(-,+)$ there is a constant $c_1>0$ such that
\begin{equation}\label{eq:opposite}
 \log p_{\D\C}(M)=-M I_{\D\C,M}(v_J)-\log M+
 O\!\left(1+\frac{M}{V_\D(M)^2}\exp\!\left(-\frac{c_1}{\sqrt q}\right)\right).
\end{equation}
\end{theorem}

Put $W=M/V_\D(M)^2=\sqrt M/(\log M)^{2a_\D}$. The error bound in \eqref{eq:opposite} is $o(W/(\log M)^A)$ for every fixed $A>0$. Since $q^{-1/2}=(\log M)^{3s_0/16}$ and $3s_0/16<1$, the bound still grows faster than $\log M$. Thus \eqref{eq:opposite} leaves the logarithmic correction for this pair undetermined. For $(+,+)$ the two coordinates have a common maximum, giving the bounded remainder in \eqref{eq:refined}. For $(-,+)$ we compare their decreases from this maximum.

The finite rates in \eqref{eq:refined} cannot all be replaced by their limits to within an error of order $\log M$ in the logarithms of the probabilities. We give the argument at the end of Section~\ref{sec:jointopt}. For $(+,+)$ the logarithmic corrections cancel on subtracting the two marginal logarithms.

Since $F_\C(x)=-x^{-1/4}P(x)$, the signs $\sg_\C=+1$ and $-1$ describe the negative and positive tails of $P$, respectively. The rates in \eqref{eq:ld} add on the scale $M$. The smaller scale $Mq$ in \eqref{eq:ratioLD} still tends to infinity. The two positive coefficients in Section~\ref{sec:sign} give the same direction of change in \eqref{eq:ratioSign} for both circle tails, although the sizes of the changes need not agree.

To compare the marginal results, take $T=\sqrt X$ and $H=(\sqrt2-1)T$, so $I=[X,2X]$. Writing $V=V_i(M)$ gives $M\sim V^4/(4\log V)^{4a_i}$. Thus for $V\to\infty$ and
$V\le c_i'(\log_2 X)^{1/4}(\log_3 X)^{a_i}$ with $c_i'>0$ sufficiently small, Theorem~\ref{th:ld} gives
\[
 -\log\PP_I(\sg_i F_i>V)
 \sim \frac{27}{256\,4^{4a_i}(D_i^{\sg_i})^3}
          \frac{V^4}{(\log V)^{4a_i}}.
\]
For this assertion take $J=\{i\}$ and $v_i=1$ and invert $V_i$ on its increasing branch. In \cite[Theorems~1.3 and~1.6]{L25} the corresponding quantity is bounded above and below by constant multiples of $V^4/(\log V)^{4a_i}$. The exponents of $\log_3 X$ in the upper endpoints printed in the cited preprint are
\[
 b_\D=2^{4/3}-7/4,\qquad b_\C=2^{4/3}-17/12 .
\]
For the divisor problem $a_\D>b_\D$. We make no claim of a wider two-sided range for the circle problem.\footnote{We use the statement of Theorem~1.6 in arXiv:2410.03652v1 for this comparison. Inserting the upper bound $\lambda\asymp(\log_2 X)^{3/4}(\log_3 X)^{-5/4}$ from Theorem~6.2 into the balance $V\asymp\lambda^{1/3}(\log\lambda)^{2^{1/3}-1}$ suggested by Lemma~2.1(2) and Section~5 gives the exponent $2^{1/3}-17/12$. Our proof does not use either endpoint.}

\subsection{Lower bounds at larger thresholds}

\begin{theorem}\label{th:more}
Let $T,M\to\infty$ and fix a nonempty $J\subseteq\{\D,\C\}$, signs and thresholds. For each fixed $A>0$ there is $C>0$ such that
\[
 p_J(M)\ge \exp(-CM)\qquad(M\le L^A).
\]
The constant may depend on $A,\eta$ and the thresholds. Beyond the range of Theorem~\ref{th:ld} we assert only this lower bound.
\end{theorem}

For the next theorem put
\[
 U=L^{1/4}(\log L)^{-3/4},\qquad B_0=\frac{8}{2^{3/4}(\log 2)^{1/4}} .
\]
\begin{theorem}\label{th:CK}
Fix $0<\rho<1$ and put
\[
 B_\D=B_0\big(\rho^{1/4}+(1-\rho)^{1/4}\big),\qquad
 B_\C=B_0\rho^{1/4}.
\]
For $0<\epsilon<B_\C$ let $\alpha_0\in(0,1)$ be the unique solution of
\[
 \alpha_0(1-\log\alpha_0)=1-\epsilon/B_\D .
\]
For fixed $\rho,\epsilon$, any fixed $\tau>0$ and any prescribed pair of signs,
\begin{multline*}
 \PP_I\left(\sg_i F_i(x)>\exp((B_i-\epsilon)U)
                       \text{ for }i=\D,\C\right)\\
 \ge \exp\!\left\{-\exp\!\left(\tfrac34(\alpha_0 B_\D+\tau)U\log L\right)\right\}
\end{multline*}
for all sufficiently large $T$, depending on $\eta,\rho,\epsilon,\tau$.
\end{theorem}
The function $f(\alpha)=\alpha(1-\log\alpha)$ increases strictly from $0$ to $1$ on $(0,1)$ and satisfies $f(\alpha)>\alpha$. Hence $\alpha_0B_\D<B_\D-\epsilon$. One may choose $\tau$ so that the coefficient inside the inner exponential is strictly smaller than $\tfrac34(B_\D-\epsilon)$ while keeping both heights fixed.

For each prescribed pair of signs, both inequalities hold at the same point $x$. The point may depend on the pair. For example, $\rho=1/2$ gives $B_\D=8/(\log 2)^{1/4}$ and $B_\C=4/(\log 2)^{1/4}$. The scale of the classical reverse-sign bounds of Corr\'adi and K\'atai \cite{CK,Sound} is expressed here in terms of the length $H$ in the variable $t=\sqrt x$. For $H\ge T^\theta$ with fixed $\theta>0$ we have $L=\log_2 x+O_\theta(1)$ throughout $I$. At the shortest admissible length, $L=\log_3 T+O_\eta(1)$. All assertions are unconditional.

\subsection{Outline of the proofs}
Write $n=mk^2$ with $m$ squarefree. One choice of phase for $\sqrt m$ acts on every harmonic indexed by $k$. Section~\ref{sec:count} records how the coefficients depend on the prime divisors of $m$. Section~\ref{sec:sharp} uses one Poisson factor for these harmonics. We separate the squarefree indices according to divisibility by $2$ or $5$ and choose the levels in each class before estimating the ordinary measure.

Every squarefree index $m$ contributing to the circle series also occurs in the divisor series. Its initial weights satisfy $w_\D(m)\le w_\C(m)/2$, and both corresponding harmonic sums are uniformly bounded. This comparison need not hold for individual harmonics. For instance, when $b=3^j$, the terms with indices $b^2$ and $4b^2$ in the divisor and circle sums have the same frequency but their amplitudes are in the ratio $(2j+1)/2$. In Section~\ref{sec:model} the small ratio $q$ allows us to expand the joint logarithmic Laplace transform about its two marginals. Proposition~\ref{prop:finiteI} in Section~\ref{sec:transfer} lets us optimize before taking the limit, so the errors in the two marginal rates cancel in \eqref{eq:ratioLD}. For \eqref{eq:refined}--\eqref{eq:opposite} we reserve a family of bounded independent summands and tilt them a second time to place their mean inside a prescribed box. A comparison of characteristic functions transfers the estimate to the original interval. Section~\ref{sec:sign} isolates the contribution of the prime $2$ and proves both lower bounds for $\Psi$. The negative circle tilt requires estimates near a quarter period and an average over the remaining split primes after fixing the bits at $5,13,17$. Section~\ref{sec:sim} uses products of small primes to prescribe both signs at larger heights.

\section{Two analytic estimates}\label{sec:analytic}
We use $e(t)=\exp(2\pi\ii t)$. The parameters in the two Vorono\"i formulae are
\[
\begin{array}{c|cccc}
 i&A_i(n)&\kappa_i&\ell_i&\beta_i\\ \hline
 \D&d(n)&1/(\pi\sqrt2)&2&-\pi/4\\
 \C&r(n)&1/\pi&1&\pi/4
\end{array}
\]
Write $w_i(n)=A_i(n)n^{-3/4}$ and
\[
 S_{i,N}(t)=\kappa_i\sum_{n\le N}w_i(n)
                   \cos(2\pi\ell_i\sqrt n\,t+\beta_i).
\]
For $T\le t\le 2T$ the classical truncated formulae, with $N=\lfloor T^2\rfloor$, give
\begin{equation}\label{eq:vor}
 F_i(t^2)=S_{i,N}(t)+O_\epsilon(T^{-1/2+\epsilon}).
\end{equation}
For $\D$ see \cite[(12.4.4)]{Titch} or \cite[(3.9)]{L26}. For $\C$ we use \cite[Theorem~5]{Popov}. The sum in (3) of that paper includes the origin, so its remainder is $P(x)+1$ in our notation. With $x=t^2$ the error in \cite[(5.2)]{Popov}, before normalization, is
\[
 \ll (x/N)^{1/2}\overline r(x)+\overline r(N)\log N
 \ll_\epsilon T^\epsilon,
 \qquad \overline r(u)=\exp(\log u/\log_2 u).
\]
The extra unit contributes $t^{-1/2}$ after normalization. Changing the weight of an endpoint affects \eqref{eq:vor} by $O_\epsilon(T^{-1/2+\epsilon})$, since $r(n)\le4d(n)\ll_\epsilon n^\epsilon$.

\begin{lemma}\label{lem:tail}
For $2\le N\le T^2$, $1\le H\le T$ and $0<\epsilon<1/2$,
\begin{equation}\label{eq:tail}
 \frac1H\int_T^{T+H}|F_i(t^2)-S_{i,N}(t)|^2\diff t
 \ll_\epsilon \frac{\log^3(2N)}{\sqrt N}
      +\frac{\log^4(2T)}H+T^{-1+\epsilon}.
\end{equation}
Also $\int_T^{2T}|F_i(t^2)|^2\diff t\ll T$ for $T\ge1$.
\end{lemma}
\begin{proof}
For any interval $J'$ of length $h\ge1$ and complex coefficients $b_n$ of finite support,
\begin{equation}\label{eq:mv}
 \int_{J'}\Big|\sum b_n e(\ell_i\sqrt n\,t)\Big|^2\diff t
             \ll\sum (h+\sqrt n)|b_n|^2 .
\end{equation}
Let $t_0$ be the midpoint of $J'$ and put $\operatorname{sinc}(u)=\sin(\pi u)/(\pi u)$, with the value $1$ at $0$. A constant multiple of $\operatorname{sinc}^2((t-t_0)/(2h))$ majorizes the indicator of $J'$. Its Fourier transform is $O(h)$ and vanishes outside $[-1/(2h),1/(2h)]$. For fixed $n$, only the $O(1+\sqrt n/h)$ indices $m$ with $|\sqrt m-\sqrt n|\le 1/(2h\ell_i)$ can contribute. The inequality $2|b_nb_m|\le |b_n|^2+|b_m|^2$ now yields \eqref{eq:mv}.

Since $d(n)^2\le d_4(n)$, where $d_4$ counts ordered factorizations into four factors, we have $\sum_{n\le y}A_i(n)^2\ll y\log^3(2y)$. Partial summation gives
\[
 \sum_{n>N} w_i(n)^2\ll\frac{\log^3(2N)}{\sqrt N},
 \qquad
 \sum_{n\le T^2}\sqrt n\,w_i(n)^2\ll\log^4(2T).
\]
Apply \eqref{eq:mv} with $h=H$ to $N<n\le\lfloor T^2\rfloor$ and use \eqref{eq:vor} with $\epsilon/2$ in place of $\epsilon$. This proves \eqref{eq:tail}. Taking the full sum and $h=T$ proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:singular}
Let $T\ge2$ and put $N=\lfloor T^2\rfloor$. For any fixed $\epsilon>0$,
\[
 \int_0^1 |S_{i,N}(t)|\,\frac{\diff t}{\sqrt t}
 +\int_1^T|F_i(t^2)-S_{i,N}(t)|\,\frac{\diff t}{\sqrt t}
 \ll_\epsilon T^\epsilon .
\]
\end{lemma}
\begin{proof}
For $0\le t\le T^{-1}$ use $|S_{i,N}(t)|\ll\sqrt T\log(2T)$. On the rest of the first interval, Cauchy--Schwarz and \eqref{eq:mv} give
\[
 \int_{T^{-1}}^1 |S_{i,N}(t)|\,\frac{\diff t}{\sqrt t}
 \le (\log T)^{1/2}\left(\int_0^1|S_{i,N}(t)|^2\diff t\right)^{1/2}
 \ll (\log(2T))^{5/2}.
\]
On $[U,2U]$, $1\le U\le T$, first use \eqref{eq:vor} at scale $U$ and then \eqref{eq:mv} for $\lfloor U^2\rfloor<n\le N$. By the sums in the preceding proof,
\[
 \int_U^{2U}|F_i(t^2)-S_{i,N}(t)|^2\diff t
 \ll_\epsilon U^\epsilon+\log^4(2T).
\]
Here and below the bounded initial range is covered by increasing the implied constant. Apply Cauchy--Schwarz with $\int_U^{2U}t^{-1}\diff t=\log 2$ and sum over the dyadic intervals.
\end{proof}

\section{Ordering squarefree coefficients}\label{sec:count}
Let $\sfq_i$ consist of squarefree $m$ with $A_i(m)>0$. Write
\[
 y_i(m)=m/A_i(m)^{4/3},\qquad w_i(m)=y_i(m)^{-3/4}.
\]
Let $\chi$ be the nonprincipal character modulo $4$. Define
\begin{align}
 c_\D&=\frac{1}{\Gamma(z_\D)}
     \prod_p (1+s_0/p)(1-1/p)^{s_0},\label{eq:cd}\\
 c_\C&=\frac{4^{4/3}(\pi/4)^{z_\C}}{\Gamma(z_\C)}
   \prod_p (1+b_p/p)\big((1-1/p)(1-\chi(p)/p)\big)^{z_\C},
 \label{eq:cc}
\end{align}
where $b_2=1$, $b_p=s_0$ for $p\equiv1\bmod4$ and $b_p=0$ for $p\equiv3\bmod4$. Both products converge absolutely. Denote by $\nu_i$ the law of independent bits $(\xi_p)_p$ with
\[
 \nu_i(\xi_p=1)=\frac{b_{i,p}}{p+b_{i,p}},
 \qquad b_{\D,p}=s_0,\quad b_{\C,p}=b_p .
\]
For $m$ let $\xi(m)_p=\mathbf1_{p\mid m}$. We need the distribution of these indicators after ordering by $w_i(m)$. The unmarked counts are due to Lau \cite[(2.1) and Section~4 following (4.2)]{Lau}. The finite restrictions in the following lemma also follow from Karak and Mahatab \cite[Theorem~2.1]{KM}. We give the reduction and a direct proof to make the constants explicit.

\begin{lemma}\label{lem:count}
For a bounded function $g$ of finitely many bits,
\begin{equation}\label{eq:count}
 \sum_{\substack{m\in\sfq_i\\y_i(m)\le Y}}g(\xi(m))
  =\big(c_i\E_{\nu_i}g+o(1)\big)Y(\log Y)^{z_i-1}.
\end{equation}
If $m_j$ lists $\sfq_i$ in decreasing order of $w_i$, then
\begin{align}
 w_i(m_j)&\sim c_i^{3/4}j^{-3/4}(\log j)^{a_i},\label{eq:order}\\
 \sum_{j\le R} w_i(m_j)g(\xi(m_j))
   &=\big(4c_i^{3/4}\E_{\nu_i}g+o(1)\big)V_i(R).
   \label{eq:rank}
\end{align}
\end{lemma}

\begin{remark}
For a finite set of primes $S$, use \cite[(2.2)]{KM} with
\[
 a(n)=\mu(n)^2\frac{A_i(n)}{A_i(1)}
      \mathbf1_{(n,\prod_{p\in S}p)=1},\qquad
 q=\tfrac43,\qquad x=A_i(1)^{4/3}Y.
\]
This function is multiplicative and $a(1)=1$. Its prime powers are bounded by $2$ and $a(n)\ll_\epsilon n^\epsilon$. Away from finitely many primes, its prime values are the constant $2$ over $\mathbb Q$ in the divisor case and the values $2,0$ on the split and inert classes of $\mathbb Q(\ii)$ in the circle case. The exponent $\theta_q$ of \cite{KM} is therefore $z_i$. On the support of $a$ one has $na(n)^{-q}=A_i(1)^{4/3}y_i(n)$, with $A_\C(1)=4$. The product for the leading coefficient in the variable $Y$ is
\[
 c_i\prod_{p\in S}(1+b_{i,p}/p)^{-1}.
\]
Inclusion--exclusion for the primes required to divide $n$ supplies the complementary factors $b_{i,p}/(p+b_{i,p})$, proving \eqref{eq:count} by linearity.
\end{remark}

\begin{proof}[Direct proof of Lemma~\ref{lem:count}]
It suffices to take $g$ to be the indicator of one pattern at a fixed finite set of primes. If it cannot occur on $\sfq_i$, both sides of the asserted counting asymptotic have zero main term and the sum vanishes. For a possible pattern put $D_g(s)=\sum_{m\in\sfq_i}g(\xi(m))y_i(m)^{-s}$. For $\Re s>1$, the two unrestricted series have Euler products
\[
 \prod_p(1+2^{4s/3}p^{-s})\quad\text{or}\quad
 4^{4s/3}(1+2^{-s})\prod_{p\equiv1\ (4)}(1+2^{4s/3}p^{-s}).
\]
Imposing a pattern fixes the summand in each of finitely many local factors. Extract $\zeta(s)^{2^{4s/3}}$ in the first case and $(\zeta(s)L(s,\chi))^{2^{4s/3}/2}$ in the second. We use the logarithms defined by the Euler products in $\Re s>1$. The remaining products converge locally normally for $\Re s>1/2$ by cancellation of the linear terms at all unmodified odd primes. Since $\zeta$ and $L(s,\chi)$ have no zeros on $\Re s=1$, the chosen logarithms continue locally across that line away from $s=1$. In particular $D_g$ is bounded on compact portions of the closed right half-plane $\Re s\ge1$ away from $1$.

Put $z=z_i$ and $A=\Gamma(z)c_i\E_{\nu_i}g$. At $s=1$ the regular factors give $A$, using $L(1,\chi)=\pi/4$ and the local probabilities in $\nu_i$. As $w\to0$ in $\Re w>0$,
\[
 D_g(1+w)=A w^{-z}\big(1+O_g(|w|\log(2/|w|))\big).
\]
Indeed the exponent of the pole is $z+O(w)$, and $w^{-O(w)}=1+O(|w|\log(2/|w|))$.

Put $u_m=\log y_i(m)$. For $R\to\infty$ consider the positive measure
\[
 \mu_R=R^{1-z}\sum_{m\in\sfq_i}g(\xi(m))\ee^{-(1+1/R)u_m}\delta_{u_m-R}.
\]
For a Schwartz function $f$ with compact Fourier support use the convention $\widehat f(t)=\int_\R f(v)\ee^{-\ii tv}\diff v$. Fourier inversion and $t=q/R$ give
\[
 \mu_R(f)=\frac{1}{2\pi}\int_\R\widehat f(q/R)\ee^{-\ii q}
       R^{-z}D_g(1+(1-\ii q)/R)\diff q .
\]
On the support $|q|\le C_f R$ the scaled series is $\ll_{f,g}(1+|q|)^{-z}$. For $|q|\le\eta_0 R$ with $\eta_0$ small this follows from the local expansion. On the remainder use compact boundedness away from the pole. Since $z>1$, dominated convergence and Fourier inversion of the gamma density at $1$ give
\[
 \lim_{R\to\infty}\mu_R(f)=
 \frac{A\widehat f(0)}{2\pi}\int_\R\frac{\ee^{-\ii q}}{(1-\ii q)^z}\diff q
 = \frac{A\ee^{-1}}{\Gamma(z)}\int_\R f(v)\diff v .
\]
The bound for $\mu_R(f)$ is uniform over translates of $f$. By dilating the square modulus of a bandlimited Schwartz function nonzero at the origin we obtain a nonnegative majorant of a unit interval. Hence $\sup_v\mu_R([v,v+1])\ll_g1$. Smooth cutoffs on the Fourier side approximate every Schwartz function in the Schwartz topology. The unit-interval bound makes this approximation uniform in the integrals against $\mu_R$, giving vague convergence.

To recover the count, use the identity
\[
 \sum_{\substack{m\in\sfq_i\\ y_i(m)\le\ee^R}}g(\xi(m))
 =\ee^{R+1} R^{z-1}
   \int_{(-\infty,0]}\ee^{(1+1/R)v}\diff\mu_R(v).
\]
The contribution to the integral from $v<-B$ is $O_g(\ee^{-B})$ uniformly in $R$. On $[-B,0]$ the integrand tends uniformly to $\ee^v$ and neither endpoint is an atom of the limiting measure. Taking $R\to\infty$ and then $B\to\infty$ proves \eqref{eq:count}.

There are no ties. Equality of $y_i(m)$ and $y_i(n)$ implies $(m/n)^3=(A_i(m)/A_i(n))^4$. Thus $4$ divides every valuation of $m/n$, which is squarefree in numerator and denominator. Hence $m=n$. Inverting \eqref{eq:count} for $g=1$ yields
\[
 y_i(m_j)\sim\frac{j}{c_i(\log j)^{z_i-1}},
 \qquad \frac1j\sum_{\ell\le j}g(\xi(m_\ell))\longrightarrow\E_{\nu_i}g .
\]
The second limit follows by using $Y=y_i(m_j)$ in both counts. This gives \eqref{eq:order}, and partial summation gives \eqref{eq:rank}.
\end{proof}

For later use put $\mathcal P_\D=\{p:p\text{ prime}\}$ and $\mathcal P_\C=\{p:p\equiv1\bmod4\}$. For $m\in\sfq_i$ we have
\begin{equation}\label{eq:ratio}
 \frac{A_i(mk^2)}{A_i(m)}=
 h_i(k,\xi(m)),\qquad
 h_i(k,\xi)=\prod_{\substack{p^a\parallel k\\p\in\mathcal P_i}}
              (1+a(2-\xi_p)).
\end{equation}
Indeed $r(n)=4\sum_{d\mid n}\chi(d)$. At $p^a\parallel k$ the divisor ratio is $2a+1$ if $p\nmid m$ and $a+1$ if $p\mid m$. The circle ratio has the same values at split primes and is $1$ at $2$ and at inert primes. In particular $h_i(k,\xi)\le d(k^2)$ and
\[
 \bar h_i(k):=\E_{\nu_i}h_i(k,\xi)
  =\prod_{\substack{p^a\parallel k\\p\in\mathcal P_i}}
            \left(1+a\left(2-\frac{s_0}{p+s_0}\right)\right).
\]

\section{A compact kernel and the proof of Theorem~\ref{th:sharp}}\label{sec:sharp}
\subsection{Keeping the phase until after the frequency shift}
Use the Fourier convention $\widehat K(u)=\int K(t)e(-ut)\diff t$. For $|\beta|<\pi/2$ put $\alpha=1-2|\beta|/\pi$ and let $K$ be the probability density proportional to
\[
 \mathbf1_{0<t<1}\,t^{\alpha-1}\ee^{-t}(1-t).
\]
We adapt the frequency shift in \cite[Section~2]{L26}. The gamma density $\mathbf1_{t>0}t^{\alpha-1}\ee^{-t}/\Gamma(\alpha)$ has transform $(1+2\pi\ii u)^{-\alpha}$, whose argument has absolute value at most $\pi/2-|\beta|$. Multiplication by $(1-|t|)_+$ convolves the transform with the nonnegative function $\operatorname{sinc}^2 u$. This follows by Fubini since the density and the transform of the tent function are integrable. The resulting values lie in the same closed sector, also after normalizing $K$. Consequently
\begin{equation}\label{eq:sector}
 \Re(\ee^{\ii\beta}\widehat K(u))\ge0,\qquad
 \Re\widehat K(u)\ge0 .
\end{equation}
Write $K_T(t)=T^{-1}K(t/T)$ and, for finitely many positive $\lambda_j$ and $0\le r_j<1$, put
\[
 W(t)=\prod_j\frac{1-r_j^2}{|1-r_j e(\lambda_jt)|^2},\qquad
 B=\sum_j \log\frac{1+r_j}{1-r_j},\qquad Z=\int W(t)K_T(t)\diff t .
\]

\begin{proposition}\label{prop:phase}
We have $Z\ge1$ and $0\le W\le\ee^B$. Every frequency $\lambda$ satisfies
$\int\cos(2\pi\lambda t+\beta)W(t)K_T(t)\diff t\ge0$.
For $\lambda=k\lambda_j$ with $k$ a positive integer the integral is at least $Zr_j^k\cos\beta$.
\end{proposition}
\begin{proof}
The $j$th factor is $\sum_{h\in\Z}r_j^{|h|}e(h\lambda_jt)$ and is bounded by $(1+r_j)/(1-r_j)$. The product expansion is absolutely convergent, so frequencies may coincide. Each exponential $e(\omega t)$ integrates to $\widehat K(-T\omega)$ against $K_T$. By \eqref{eq:sector} the all-zero choice gives $Z\ge1$, and the integral of each cosine against $WK_T$ is nonnegative.

Now subtract $r_j^k W(t)$ from $e(k\lambda_jt)W(t)$. For $r_j>0$ the coefficient in coordinate $j$ becomes
\[
 r_j^{|h-k|}-r_j^{k+|h|}\ge0
 \qquad(h\in\Z).
\]
All other factors still have nonnegative coefficients. Multiply the difference by $\ee^{\ii\beta}$ and integrate before taking real parts. By \eqref{eq:sector} the result has nonnegative real part, so the desired lower bound is $r_j^k Z\cos\beta$. For $r_j=0$ it follows from the first assertion.
\end{proof}

For example, if $G(t)=\sum_n f_n e(\lambda_nt)$, $f_n\ge0$, $\sum f_n<\infty$, and $W$ uses the indices in a finite set $\mathcal M$, then for $0<Y<T$,
\[
 \max_{Y\le t\le T}\Re(\ee^{\ii\beta}G(t))
 \ge \cos\beta\sum_{j\in\mathcal M}r_j f_j
        -O_\beta\big(G(0)\ee^B(Y/T)^\alpha\big).
\]
Indeed let $m_*$ denote the maximum on $[Y,T]$ and let $\mu$ be the probability measure with density $WK_T/Z$. The full average is at most $m_*+2G(0)\mu([0,Y])$, since $|m_*|\le G(0)$. Now $\mu([0,Y])\ll_\beta\ee^B(Y/T)^\alpha$. In comparison with \cite[Theorem~1.2]{L26}, the bound retains $\cos\beta$ at the endpoint exponent $\alpha$ and compact support removes a logarithm in the error term.

\subsection{Separating two classes of squarefree indices}
Fix $i$ and write $T=\sqrt X$, $N=\lfloor T^2\rfloor$. We use one Poisson factor for each selected squarefree part $m$. The same factor controls all the harmonics $mk^2$. Their relative weights depend on the prime divisors of $m$, so it pays to choose the levels separately in two classes. Put
\[
 p_\D^\circ=2,\qquad p_\C^\circ=5,\qquad p=p_i^\circ,\qquad
 \pi_a=\nu_i(\xi_p=a)\quad(a=0,1).
\]
Here $\pi_1=s_0/(p+s_0)$ for both choices of $p$. Order the elements of $\sfq_i$ with $\xi_p=a$ by decreasing $w_i$, writing $m_{a,j}$ for the $j$th element. Set
\[
 c_i^{(a)}=c_i\pi_a,\qquad
 \bar h_i^{(a)}(k)=\E_{\nu_i}\big(h_i(k,\xi)\mid\xi_p=a\big).
\]
In the product for $\bar h_i(k)$ only the factor at $p$ changes, to $1+e(2-a)$ if $p^e\parallel k$. Applying \eqref{eq:count} with the extra indicator $\mathbf1_{\xi_p=a}$ and repeating the inversion and partial summation in Lemma~\ref{lem:count}, we obtain, for each fixed $k$,
\begin{equation}\label{eq:conditional}
 \sum_{j\le R}w_i(m_{a,j})h_i(k,\xi(m_{a,j}))
 =\big(4(c_i^{(a)})^{3/4}\bar h_i^{(a)}(k)+o(1)\big)V_i(R).
\end{equation}

\paragraph{Choice of levels within a class.}
Let $B_*\to\infty$ with $4B_*\le\log X$. Allocate $B_a=\theta_aB_*$ to class $a$, where $\theta_0+\theta_1=1$ and each $\theta_a>0$ is fixed. In the next construction suppress the class index except on $B_a$ and $D_a$. For a fixed $K_0$ put
\[
 Q(r)=\sum_{k\le K_0}\frac{\bar h_i^{(a)}(k)}{k^{3/2}}r^k,\qquad
 g(r)=\log\frac{1+r}{1-r}.
\]
Take $0=r^{(0)}<r^{(1)}<\cdots<r^{(d)}<1$ and positive $q_l$ with
\[
 q_l\le Q(r^{(l)})-Q(r^{(l-1)}),\qquad
 g_l=g(r^{(l)})-g(r^{(l-1)}),\qquad
 q_1/g_1\ge\cdots\ge q_d/g_d .
\]
Define
\begin{equation}\label{eq:grid}
 D_a=\sum_{l=1}^d q_l^{4/3}g_l^{-1/3},\qquad
 u_l=(q_l/g_l)^{4/3}/D_a,\qquad R_l=\lfloor u_lB_a\rfloor .
\end{equation}
The $R_l$ are nonincreasing. For $j\le R_1$ take $r_{a,j}$ to be the highest level $r^{(l)}$ with $j\le R_l$. Since $\sum_l g_lu_l=1$, the cost in this class is $\sum_l g_lR_l\le B_a$. Moreover,
\[
 \sum_l q_lu_l^{1/4}=D_a^{3/4},\qquad
 r_{a,j}^k=\sum_l\mathbf1_{j\le R_l}
  \big((r^{(l)})^k-(r^{(l-1)})^k\big).
\]
These levels attain the maximum of $\sum_l q_lu_l^{1/4}$ under $\sum_l g_lu_l\le1$ by H\"older's inequality.

\paragraph{A single average for the two classes.}
Use the product $W$ of all the chosen factors with frequencies $\ell_i\sqrt{m_{a,j}}$ and parameters $r_{a,j}$. Its cost is at most $B_*$. We use one normalizing integral $Z$ for this product. By the conditional version of \eqref{eq:order} and $A_i(m)\ll m^{3/8}$ we have $m_{a,j}\ll (1+j)^2$. Thus $m_{a,j}k^2\ll K_0^2(1+\log X)^2=o(N)$ for the selected terms. Each occurs once by uniqueness of the squarefree part. All omitted terms have nonnegative integrals by Proposition~\ref{prop:phase}. The contribution of class $a$ to $Z^{-1}\int S_{i,N}WK_T$ is at least
\[
 \frac{\kappa_i}{\sqrt2}\sum_{j\le R_1}w_i(m_{a,j})
 \sum_{k\le K_0}\frac{h_i(k,\xi(m_{a,j}))}{k^{3/2}}r_{a,j}^k .
\]
Insert the level decomposition, apply \eqref{eq:conditional} and use $V_i(R_l)/V_i(B_*)\to(u_l\theta_a)^{1/4}$. After summing over $a$, the coefficient of $4\kappa_i V_i(B_*)/\sqrt2$ in this lower bound is at least
\[
 \sum_{a=0}^1(c_i^{(a)}D_a)^{3/4}\theta_a^{1/4}+o(1).
\]
For these fixed grids, equality in H\"older's inequality gives the optimal allocation
\[
 D=\pi_0D_0+\pi_1D_1,\qquad
 \theta_a=\frac{\pi_a D_a}{D}.
\]
With this choice, the two classes together yield
\begin{equation}\label{eq:profit}
 \frac1Z\int S_{i,N}WK_T
 \ge\left(\frac{4\kappa_i}{\sqrt2}(c_iD)^{3/4}+o(1)\right)V_i(B_*).
\end{equation}
Only finitely many fixed harmonics and levels occur, so the error is uniform as $B_*\to\infty$ subject to $4B_*\le\log X$.

\subsection{From the weighted mean to ordinary measure}
\begin{proof}[Completion of the proof of Theorem~\ref{th:sharp}]
Take $\delta=10^{-5}$ and $B_*=(1-\delta)b/4$. We use $Z\ge1$ and $K_T(t)\ll (Tt)^{-1/2}$. By Lemma~\ref{lem:singular}, replacing the average in \eqref{eq:profit} by the integral of $F_i(t^2)WK_T/Z$ over $[1,T]$ incurs an error $\mathcal E$ satisfying
\[
 |\mathcal E|\ll_\epsilon \ee^{B_*}T^{-1/2+\epsilon}
 \le T^{-\delta/2+\epsilon}=o(1)
 \qquad (0<\epsilon<\delta/2).
\]
Since $V_i(B_*)\sim((1-\delta)/4)^{1/4}V_i(b)$, the lower bound for the new average, divided by $V_i(b)$, is
\[
 2\kappa_i(1-\delta)^{1/4}(c_iD)^{3/4}+o(1).
\]
For the two pairs of grids in Appendix~\ref{sec:cert}, this coefficient exceeds $c_i^*+\delta'$ with $\delta'=10^{-7}$ in both cases. Thus for all sufficiently large $b$ the average exceeds $(c_i^*+\delta')V_i(b)$, uniformly for $X\ge\ee^b$.

Let $E=\{1\le x\le X:F_i(x)>c_i^*V_i(b)\}$ and $m=|E|$. The contribution from $t^2\notin E$ is at most $c_i^* V_i(b)$, since the total mass is at most one. Using $W/Z\le\ee^{B_*}$ and $t=\sqrt x$ on the remaining set gives
\[
 \delta' V_i(b)\ll \ee^{B_*} X^{-1/4}
            \int_E |F_i(x)|x^{-3/4}\diff x .
\]
On $[Y,2Y]$ Lemma~\ref{lem:tail} gives $\int_Y^{2Y}|F_i(x)|^2\diff x\ll Y$ by the same change of variables. Cauchy--Schwarz now yields
\[
 \int_E |F_i(x)|x^{-3/4}\diff x
 \ll\sum_{\substack{Y=2^j\\ 1\le Y\le X}}
                Y^{-1/4}\min(Y,m)^{1/2}\ll m^{1/4},
\]
where we split the sum at $Y=m$. Raising to the fourth power gives
\[
 |E|\gg X V_i(b)^4\exp(-(1-\delta)b).
\]
Choose an absolute $A>0$ so that the last lower bound holds with factor $2A$ for both $i$. Since $V_i(b)^4\ee^{\delta b}\to\infty$, we may increase $b_0$ so that
\[
 X\ee^{-b}\le A X V_i(b)^4\ee^{-(1-\delta)b}\qquad(b\ge b_0).
\]
Removing $[1,X\ee^{-b})$ from $E$ costs at most $X\ee^{-b}$, which proves both inequalities in \eqref{eq:main}. For $b=\log X$ the remaining measure tends to infinity, so the set contains arbitrarily large arguments. Since $V_i(\log x)\le V_i(\log X)$ for $e\le x\le X$, we obtain the two assertions about extreme values.
\end{proof}

\section{The joint Laplace transform}\label{sec:model}
Assign to each squarefree integer $m$ an independent uniform variable $U_m$ on $[0,1]$. The two problems use the \emph{same} $U_m$. Define
\[
 G_i(u,\xi)=\kappa_i\sum_{k\ge1}\frac{h_i(k,\xi)}{k^{3/2}}
             \cos(2\pi\ell_i k u+\beta_i).
\]
By \eqref{eq:ratio} and $\sum_{k\ge1}d(k^2)k^{-3/2}<\infty$ the series converges uniformly in $u,\xi$. It has mean zero in $u$ and its $k=1$ term has a nonzero coefficient at frequency $\ell_i$. Denote the truncation to $k\le K$ by $G_{i,K}$. The finite model for $S_{i,N}$ is
\[
 Y_{i,N}=\sum_{\substack{m\in\sfq_i\\m\le N}}
          w_i(m)G_{i,\lfloor\sqrt{N/m}\rfloor}(U_m,\xi(m)).
\]
For $\sigma\in\{-1,1\}$ put
\begin{equation}\label{eq:D}
 D_i^\sigma=c_i\int_0^\infty\E_{\nu_i}\!
  \left[\log\int_0^1\exp\big(\sigma y^{-3/4}G_i(u,\xi)\big)\diff u\right]\diff y .
\end{equation}
The logarithm in \eqref{eq:D} is positive by strict convexity, since $G_i$ is nonconstant. Uniform boundedness gives $O(y^{-3/4})$ for $y\le1$, and centering followed by Taylor expansion gives $O(y^{-3/2})$ for $y\ge1$. Thus $0<D_i^\sigma<\infty$. The average over $\xi$ is taken after the logarithm, as the logarithms are summed over $m$.

For a common index $m\in\sfq_\C$ we have
\[
 \frac{w_\D(m)}{w_\C(m)}=\frac{d(m)}{r(m)}=a(\xi(m)),\qquad
 a(\xi)=\frac{1+\xi_2}{4}.
\]
Indeed every odd prime divisor of $m$ is $1\bmod 4$. For real $\lambda=(\lambda_\D,\lambda_\C)$ define, with $t=y^{-3/4}$,
\begin{equation}\label{eq:Psi}
 \Psi(\lambda)=c_\C\lambda_\D\int_0^\infty t\,
  \E_{\nu_\C}\!\left[
   a(\xi)
   \frac{\displaystyle\int_0^1 G_\D(u,\xi)
                  \ee^{\lambda_\C tG_\C(u,\xi)}\diff u}
        {\displaystyle\int_0^1 \ee^{\lambda_\C tG_\C(u,\xi)}\diff u}
              \right]\diff y .
\end{equation}
The two functions use the same $u$ and the same divisibility pattern, distributed according to $\nu_\C$. For $t\le1$ subtract $1$ from the exponential in the numerator using $\int_0^1 G_\D\diff u=0$. The denominator is at least $1$ by Jensen's inequality. For $t>1$ the quotient is bounded by $\norm{G_\D}_\infty$. Thus the integrand is $O(\min(t,t^2))$ on bounded parameter sets. The integral converges absolutely and defines a continuous function. Substituting $y=|\lambda_\C|^{4/3}v$ gives
\[
 \Psi(\lambda)=\lambda_\D|\lambda_\C|^{1/3}
     \Psi(1,\operatorname{sgn}\lambda_\C)\quad(\lambda_\C\ne0).
\]
It vanishes on the axes. Although $\int_0^1G_\D G_\C\diff u=0$ by the phase difference $\pi/2$ at each common frequency, the numerator in \eqref{eq:Psi} involves the full exponential.

Fix $A_0>0$ and put $N=\lfloor\exp(A_0M)\rfloor$. For $\lambda\in\R^J$ write
\[
 f_{J,M}(\lambda)=\frac1M\log\E\exp\left(M\sum_{i\in J}
        \frac{\lambda_iY_{i,N}}{V_i(M)}\right),\qquad
 \Lambda_J(\lambda)=\sum_{\substack{i\in J\\\lambda_i\ne0}}
               D_i^{\operatorname{sgn}\lambda_i}|\lambda_i|^{4/3}.
\]
We use the same subscript convention as for $p_J$. In particular both marginal functions use the same $N$ as the joint function.

\begin{lemma}\label{lem:mgf}
As $M\to\infty$, locally uniformly in the real parameters,
\begin{equation}\label{eq:mgf}
 f_{J,M}(\lambda)\longrightarrow\Lambda_J(\lambda).
\end{equation}
More precisely, with $q=V_\C(M)/V_\D(M)$,
\begin{equation}\label{eq:cross}
 f_{\D\C,M}(\lambda)-f_{\D,M}(\lambda_\D)-f_{\C,M}(\lambda_\C)
           =q\Psi(\lambda)+o(q).
\end{equation}
Also, for every $p\ge2$, uniformly in $N$,
\begin{equation}\label{eq:modelmoment}
 \norm{Y_{i,N}}_p\ll p^{1/4}(\log(2p))^{a_i}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{One coordinate.}
Fix $i$ and put $Y=M(\log M)^{1-z_i}$. Then $Y^{3/4}=M/V_i(M)$ and $Y(\log Y)^{z_i-1}\sim M$. By \eqref{eq:count}, for every continuous compactly supported $f$ on $(0,\infty)$ and every function $g$ of finitely many indicators,
\[
 \frac1M\sum_{m\in\sfq_i} f(y_i(m)/Y)\,g(\xi(m))
 \longrightarrow c_i\E_{\nu_i}g\int_0^\infty f(y)\diff y .
\]
This follows first for indicators of fixed intervals and then by approximation. We will also use the bound
\begin{equation}\label{eq:allscale}
 \frac1M\#\{m\in\sfq_i:y_i(m)\le vY\}
 \ll v(1+\log^+v)^{z_i-1}\qquad(v>0),
\end{equation}
where $\log^+v=\max(0,\log v)$. Indeed the count up to $x$ is $\ll x(\log(2+x))^{z_i-1}$ for all $x>0$, by \eqref{eq:count} and the positive minimum of $y_i(m)$.

Write $y=y_i(m)/Y$. The quantity $M f_{i,M}(\lambda_i)$ is a sum of terms
\[
 \log\int_0^1\exp\!\left(\lambda_i y^{-3/4}
          G_{i,\lfloor\sqrt{N/m}\rfloor}(u,\xi(m))\right)\diff u
 \qquad (m\le N).
\]
Fix $0<\delta_0<1<R$. Since $A_i(m)\ll m^{3/8}$, we have $y_i(m)=m/A_i(m)^{4/3}\gg m^{1/2}$. Thus $m\ll_R Y^2$ on $\delta_0\le y\le R$, and $\sqrt{N/m}\to\infty$ uniformly. For bounded real functions $f_1,f_2$ on $[0,1]$,
\[
 \left|\log\int_0^1\ee^{f_1(u)}\diff u-\log\int_0^1\ee^{f_2(u)}\diff u\right|
 \le \norm{f_1-f_2}_\infty.
\]
For large $M$, the error from keeping $k\le K_1$ is
$O_\lambda(\delta_0^{-3/4}\sum_{k>K_1}d(k^2)k^{-3/2})$ per logarithm. Only finitely many patterns occur at this cutoff. On each pattern the logarithm is continuous in $y$. We may therefore take $M\to\infty$ first and then $K_1\to\infty$, using \eqref{eq:allscale} to control the number of summands.

Each logarithm is $\ll_\lambda\min(y^{-3/4},y^{-3/2})$, uniformly in the truncation. Write $\Sigma_{<\delta_0}$ and $\Sigma_{>R}$ for the sums over $y<\delta_0$ and $y>R$, respectively, each divided by $M$. By \eqref{eq:allscale},
\begin{align*}
 \Sigma_{<\delta_0}&\ll_\lambda \sum_{j\ge0}(2^{-j}\delta_0)^{1/4}\ll_\lambda \delta_0^{1/4},\\
 \Sigma_{>R}&\ll_\lambda \sum_{j\ge0}(2^j R)^{-1/2}(1+\log R+j)^{z_i-1}
       \ll_\lambda R^{-1/2}(1+\log R)^{z_i-1}.
\end{align*}
These tend to zero as $\delta_0\downarrow0$ and $R\to\infty$. For $\lambda_i\ne0$ the substitution $y=|\lambda_i|^{4/3}v$ in the limiting integral gives
$f_{i,M}(\lambda_i)\to D_i^{\operatorname{sgn}\lambda_i}|\lambda_i|^{4/3}$. The case $\lambda_i=0$ is immediate. This convergence is locally uniform. Indeed $f_{i,M}$ is convex and nonnegative by centering. Bounds at the endpoints of a larger interval give a uniform bound there and hence a uniform Lipschitz bound on the smaller interval. Pointwise convergence now suffices.

\emph{The common frequencies.}
Write $\mathcal K(X)=\log\E\ee^X$. Only $m\in\sfq_\C$ occur in both sums. For such $m\le N$ put
\[
 Y_\C=M(\log M)^{1-z_\C},\quad y_m=y_\C(m)/Y_\C,\quad
 t_m=y_m^{-3/4}=\frac{M w_\C(m)}{V_\C(M)}.
\]
Abbreviate $G_{i,m}=G_{i,\lfloor\sqrt{N/m}\rfloor}(U_m,\xi(m))$ and set
\[
 A_m=\lambda_\C t_m G_{\C,m},\qquad
 B_m=\lambda_\D a(\xi(m))t_m G_{\D,m}.
\]
The corresponding summands in the joint exponent are $A_m$ and $q B_m$. For $0\le s\le1$ let
\[
 \Delta_m(s)=\mathcal K(A_m+sB_m)-\mathcal K(A_m)-\mathcal K(sB_m).
\]
Independence across $m$ gives the exact identity
\begin{equation}\label{eq:sumcross}
 f_{\D\C,M}(\lambda)-\sum_{i=\D,\C}f_{i,M}(\lambda_i)
 =\frac1M\sum_{\substack{m\in\sfq_\C\\m\le N}}\Delta_m(q).
\end{equation}

All estimates in this paragraph are uniform on a fixed compact set of parameters. Both $A_m,B_m$ are centered and bounded in absolute value by $C t_m$. We have
\[
 \Delta'_m(s)=
 \frac{\E[B_m\ee^{A_m+sB_m}]}{\E\ee^{A_m+sB_m}}
 -\frac{\E[B_m\ee^{sB_m}]}{\E\ee^{sB_m}} .
\]
For $t_m\le1$ we can subtract $1$ from each exponential in the numerators, and both denominators are at least $1$. For $t_m>1$ each quotient is bounded by $\norm{B_m}_\infty$. The second derivative is the difference of two variances of $B_m$ under the corresponding exponential tilts. Consequently
\[
 |\Delta_m'(s)|\ll\min(t_m,t_m^2),\qquad
 |\Delta_m''(s)|\ll t_m^2.
\]
In particular $\Delta_m(0)=0$ and, on $\delta_0\le y_m\le R$,
\[
 \frac{\Delta_m(q)}q=\frac{\E[B_m\ee^{A_m}]}{\E\ee^{A_m}}
                           +O_{\delta_0,R}(q).
\]
There are $O_R(M)$ indices in this range. For any parameter sequence tending to $\lambda$ the average with divisor $M$ of the ratio of expectations on the right converges to \eqref{eq:Psi} restricted to $[\delta_0,R]$. To see this, first truncate both harmonic sums at a fixed $K_1$. On this compact interval the quotients are continuous in $y$ and the parameters for each of the finitely many patterns, including the bit at $2$. The denominators are bounded below by one and the exponential arguments are bounded. Thus uniform convergence of the harmonic sums controls the truncation error as $K_1\to\infty$. Applying \eqref{eq:count} on each pattern gives precisely the law $\nu_\C$ and the factor $c_\C$.

For the tails use the first derivative bound. Splitting $y_m\le1$ into $(2^{-j-1},2^{-j}]$ and $y_m>1$ into $(2^j,2^{j+1}]$, \eqref{eq:allscale} gives
\[
 \frac1M\sum_{\substack{m\in\sfq_\C\\m\le N}}\min(t_m,t_m^2)
 \ll\sum_{j\ge0}\left(2^{-j/4}+2^{-j/2}(1+j)^{z_\C-1}\right).
\]
Since $|\Delta_m(q)|/q\ll\min(t_m,t_m^2)$, the tails of this convergent series control the contribution from $y_m$ outside $[2^{-j_0},2^{j_0}]$ uniformly in $M$ as $j_0\to\infty$. We may therefore let $\delta_0\downarrow0$ and $R\to\infty$ in \eqref{eq:sumcross} after dividing by $q$. This proves \eqref{eq:cross} along every convergent parameter sequence, hence uniformly on compact sets by continuity of $\Psi$. Together with the marginal limits this proves \eqref{eq:mgf}.

\emph{High moments.}
Order the blocks by \eqref{eq:order}, with zero summands for $m>N$. The first $\lceil p\rceil$ have total absolute size $O(V_i(p))$ for $p\ge3$. The remaining blocks are independent and centered, with absolute values at most $Cw_i(m_j)$. A centered variable bounded by $a$ in absolute value has exponential moment at most $\cosh(ta)\le\exp(t^2a^2/2)$ by convexity. Multiplying these estimates, optimizing in $t$ and integrating the resulting Gaussian tail gives an $L^p$ norm for the remaining sum of
\[
 \ll \sqrt p\left(\sum_{j>p}w_i(m_j)^2\right)^{1/2}
 \ll p^{1/4}(\log(2p))^{a_i}.
\]
Increasing the constant covers $2\le p<3$.
\end{proof}

\section{Transfer to short intervals}\label{sec:transfer}
We work first with normalized Lebesgue measure on $[T,T+H]$, writing $\E_t$ and $\PP_t$ for its mean and probability. Under $x=t^2$ the density of normalized measure on $I$ relative to $\diff t/H$ is $2t/(2T+H)\in[1/2,2]$. Thus the logarithm of any positive probability changes by $O(1)$.

\subsection{Mixed moments and exponential truncation}
In a product of $j$ cosine terms from $S_{i,N}$ every frequency is an algebraic integer
\[
 \omega=\sum_{a=1}^j\pm\ell_{i_a}\sqrt{n_a},\qquad n_a\le N .
\]
It lies in a field of degree at most $2^j$ and its conjugates have absolute value at most $2j\sqrt N$. The norm of a nonzero algebraic integer gives
\begin{equation}\label{eq:norm}
 \omega\ne0\quad\Longrightarrow\quad|\omega|\ge(2j\sqrt N)^{-2^j}.
\end{equation}
The zero frequencies give exactly the expectation obtained by using the $U_m$. Indeed the square roots of distinct squarefree integers are linearly independent over $\mathbb Q$, by the distinct sign characters in the multiquadratic field of their prime factors. This includes $m=1$. A nonzero frequency contributes at most $1/(\pi H|\omega|)$ in absolute value.

Fix $A_0>0$ and $K>1$, and put $k=\lfloor KM\rfloor$ and $N=\lfloor\exp(A_0M)\rfloor$. For each nonempty $J\subseteq\{\D,\C\}$ write
\[
 Z=(Z_i)_{i\in J},\qquad Z'=(Z_i')_{i\in J},\qquad
 Z_i=\frac{S_{i,N}(t)}{V_i(M)},\quad Z_i'=\frac{Y_{i,N}}{V_i(M)} .
\]
Both sup norms below are taken over $i\in J$. For $c>0$ satisfying $2Kc\log 2<1$ and $M\le cL$, we have, uniformly for nonnegative integers $\alpha_i$ with $\sum_{i\in J}\alpha_i\le2k$,
\begin{equation}\label{eq:transfer}
 \left|\E_t\prod_{i\in J} Z_i^{\alpha_i}
          -\E\prod_{i\in J}(Z_i')^{\alpha_i}\right|\le H^{-1+o(1)}.
\end{equation}
Indeed the logarithm of the upper bound for the reciprocal of a nonzero frequency in \eqref{eq:norm} is at most
\[
 O\big(2^{2k}\log(2kN)\big)
 \ll_{A_0,K,c}(\log H)^{2Kc\log 2}(1+L)=o(\log H).
\]
Also $\sum_{n\le N}w_i(n)\ll N^{1/4}\log(2N)$, so the sum of the absolute coefficients of the monomial is at most $\exp(O_{A_0,K}(M^2))=H^{o(1)}$. These estimates and the exact match of the constant terms prove \eqref{eq:transfer}.

For the transfer of the smaller term in \eqref{eq:cross} we need a comparison before taking the limit in \eqref{eq:mgf}. Write
\[
 \mathcal L_{J,M}(\lambda)
 =\E_t\!\left[\ee^{M\lambda\cdot Z}\mathbf1_{\norm Z_\infty\le R}\right].
\]
\begin{lemma}\label{lem:trim}
Fix $A_0>0$ and $\Lambda_0>0$. For every sufficiently large fixed $K$ take $R=D_0K^{1/4}$ with a sufficiently large absolute constant $D_0$. If $0<c<1/(2K\log 2)$ and $M\le cL$, then uniformly for $\norm\lambda_\infty\le\Lambda_0$,
\begin{equation}\label{eq:trim}
 \log\mathcal L_{J,M}(\lambda)=M f_{J,M}(\lambda)+O(\ee^{-k}).
\end{equation}
Also $\PP_t(\norm Z_\infty>R)\le \ee^{-KM}$ for all sufficiently large $M$.
\end{lemma}
\begin{proof}
Use $k=\lfloor KM\rfloor$ as above. By \eqref{eq:modelmoment} there are absolute constants $C_1,C$ such that for each fixed $K$ and all sufficiently large $M$,
\[
 \norm{Z_i'}_{2k}\le C_1 (2k/M)^{1/4}
       \left(\frac{\log(4k)}{\log M}\right)^{a_i}
       \le C K^{1/4}.
\]
Apply \eqref{eq:transfer} to the individual even powers, using
$\norm Z_\infty^{2k}\le\sum_{i\in J}|Z_i|^{2k}$ and the analogous inequality for $Z'$. Choosing $D_0$ large enough gives
\begin{equation}\label{eq:momentcut}
 \E_t(\norm Z_\infty/R)^{2k}
       +\E(\norm{Z'}_\infty/R)^{2k}\le \ee^{-5k}.
\end{equation}
Indeed $H^{-1+o(1)}=o(\ee^{-6k})$. This also proves the probability bound.

Let $U$ denote either $Z$ or $Z'$ and $S=\norm U_\infty$, and write $\E_U$ for the corresponding expectation. Set $b_0=2\Lambda_0$ and $P_k(u)=\sum_{j=0}^k u^j/j!$. For $u=M\lambda\cdot U$ one has $|u|\le b_0MS$. Taylor's formula gives
\[
 \sup_{S\le R}|\ee^u-P_k(u)|
 \le \ee^{b_0MR}\left(\frac{\ee b_0MR}{k+1}\right)^{k+1}.
\]
On $S>R$, each term of $P_k(u)$ is bounded by the corresponding term at $b_0MR$ multiplied by $(S/R)^k$. Thus \eqref{eq:momentcut} gives
\[
 \E_U[|P_k(u)|\mathbf1_{S>R}]\le
 \ee^{b_0MR}\E_U[(S/R)^{2k}]\le \ee^{b_0MR-5k}.
\]
Both errors are $O(\ee^{-2k})$ for sufficiently large $K$ since $R/K=D_0K^{-3/4}$. The sum of the absolute coefficients of $P_k(M\lambda\cdot U)$ as a polynomial in $U$ is at most $\ee^{b_0M}$. Its two expectations differ by at most $H^{-1+o(1)}$ by \eqref{eq:transfer}.

Only for the model do we need to restore the exponential outside the box. Cauchy--Schwarz and \eqref{eq:momentcut} give
\[
 \E[\ee^{M\lambda\cdot Z'}\mathbf1_{\norm{Z'}_\infty>R}]
 \le(\E\ee^{2M\lambda\cdot Z'})^{1/2}\ee^{-5k/2}
 \le \exp(C_{\Lambda_0}M-5k/2).
\]
For the last bound apply \eqref{eq:mgf} at the finitely many vertices of $[-2\Lambda_0,2\Lambda_0]^J$ and use convexity. Taking $K$ sufficiently large, we obtain
\[
 \E_t[\ee^{M\lambda\cdot Z}\mathbf1_{\norm Z_\infty\le R}]
       =\E\ee^{M\lambda\cdot Z'}+O(\ee^{-k}).
\]
All these estimates are uniform on the stated parameter cube. The model expectation is at least one by centering. Taking logarithms proves \eqref{eq:trim}.
\end{proof}

\subsection{The finite optimization problem}
For the rest of the proof we use the same $N,k,R$ for both marginal probabilities and the joint probability. For each $J$ write $v_J=(v_i)_{i\in J}$ and
\[
 \mathcal I_J(v_J)=\frac{27}{256}\sum_{i\in J}\frac{v_i^4}{(D_i^{\sg_i})^3}.
\]
The unique maximum of $\sum_{i\in J}\lambda_i\sg_i v_i-\Lambda_J(\lambda)$ on $\R^J$ occurs at $\lambda_J^*=(\lambda_i^*)_{i\in J}$ and equals $\mathcal I_J(v_J)$. Indeed, for $w,D>0$ the maximum of $uw-Du^{4/3}$ on $u\ge0$ occurs at $(3w/(4D))^3$.

Choose closed bounded intervals $\mathcal R_i$ in the open half-lines $\sg_i\lambda_i>0$ with $\lambda_i^*$ in their interiors. Put $\mathcal R_J=\prod_{i\in J}\mathcal R_i$ and take $\Lambda_0$ so large that all these boxes lie in $\norm\lambda_\infty\le\Lambda_0-1$. With $\mathcal I_*=\max_J\mathcal I_J(v_J)$, choose $A_0/2>\mathcal I_*+4$. Fix $K>\mathcal I_*+4$ large enough for Lemma~\ref{lem:trim} for all three choices of $J$ and for $R>1+\max_i v_i$. Finally take $0<c<1/(2K\log 2)$. These choices apply throughout $M\le cL$.

For $u=(u_i)_{i\in J}$ let
\begin{equation}\label{eq:finiteI}
 I_{J,M}(u)=\max_{\lambda\in \mathcal R_J}
       \left\{\sum_{i\in J}\lambda_i\sg_i u_i-f_{J,M}(\lambda)\right\}.
\end{equation}
By the uniform convergence in \eqref{eq:mgf}, $I_{J,M}(v_J)\to\mathcal I_J(v_J)$. For any $u_M\to v_J$, every maximizer $\lambda_M$ in \eqref{eq:finiteI} at $u_M$ tends to $\lambda_J^*$. Indeed, the objectives converge uniformly on $\mathcal R_J$ and each limit point must maximize the limiting objective there. In particular, the maximizer is eventually interior, so
\begin{equation}\label{eq:center}
 \partial_i f_{J,M}(\lambda_M)=\sg_i u_{M,i}\qquad (i\in J).
\end{equation}
The functions $I_{J,M}$ are Lipschitz in $u$ with a constant independent of $M$, since the slopes in \eqref{eq:finiteI} lie in a fixed bounded set.

\begin{proposition}\label{prop:finiteI}
For each nonempty $J\subseteq\{\D,\C\}$ we have
\begin{equation}\label{eq:finiteprob}
 \log p_J(M)=-M I_{J,M}(v_J)+O(M/V_\C(M)).
\end{equation}
\end{proposition}
\begin{proof}
Write $V=V_\C(M)$, so that $V\le V_i(M)$ for large $M$. We first control fluctuations about the center in \eqref{eq:center}. For any $u_M\to v_J$ let $\PP'_{\lambda_M}$ be the model law with density
$\exp(M\lambda_M\cdot Z'-M f_{J,M}(\lambda_M))$ relative to the original model. Its mean in coordinate $i$ is $\sg_i u_{M,i}$. The density factors over $m$, so distinct squarefree indices remain independent. The contribution of $m$ to coordinate $i$ is bounded in absolute value by $Cw_i(m)/V_i(M)$, and subtracting its tilted mean at most doubles this bound. The exponential moment estimate in the proof of Lemma~\ref{lem:mgf} gives, for $\tau=\pm1$,
\[
 \log\E'_{\lambda_M}\exp\!\left(\tau V(Z'_i-\sg_i u_{M,i})\right)
 \ll\frac{V^2}{V_i(M)^2}\sum_{m\in\sfq_i}w_i(m)^2\ll1 .
\]
The bound is independent of the choice of the center.

On $[T,T+H]$ define a probability law by
\[
 \frac{\mathrm d\mathbb Q_M}{\mathrm d\PP_t}
   =\frac{\ee^{M\lambda_M\cdot Z}\mathbf1_{\norm Z_\infty\le R}}
          {\mathcal L_{J,M}(\lambda_M)}.
\]
Put $\lambda'=\lambda_M+\tau (V/M)e_i$, where $e_i$ is the $i$th coordinate vector. Both parameters belong to the enlarged cube. By \eqref{eq:trim},
\begin{align*}
 \log\E_{\mathbb Q_M}\exp\!\left(\tau V(Z_i-\sg_i u_{M,i})\right)
 &=\log\frac{\mathcal L_{J,M}(\lambda')}{\mathcal L_{J,M}(\lambda_M)}
     -\tau V\sg_i u_{M,i}\\
 &=\log\E'_{\lambda_M}\exp\!\left(\tau V(Z'_i-\sg_i u_{M,i})\right)
     +O(\ee^{-k}).
\end{align*}
The exponential inequality for both signs and the union bound now give, for a sufficiently large fixed $b$ and $h=b/V$,
\[
 \mathbb Q_M(E_M)\ge\tfrac12,\qquad
 E_M=\left\{\max_{i\in J}|\sg_i Z_i-u_{M,i}|<h\right\}.
\]
Indeed the complement has probability at most $2|J|\exp(C-b)$ for some fixed $C$.

Take $u_M=v_J+2h\mathbf1$, with $\mathbf1$ the vector of ones. On $E_M$ all signed coordinates exceed $v_i+h$ and
$\lambda_M\cdot Z\le\sum_{i\in J}\lambda_{M,i}\sg_i u_{M,i}+h\sum_{i\in J}|\lambda_{M,i}|$.
Undoing the tilt on $E_M\cap\{\norm Z_\infty\le R\}$ and using \eqref{eq:trim} yields
\[
 \PP_t(E_M)\ge\tfrac12\exp\!\left(-M I_{J,M}(u_M)-O(Mh)\right)
 \ge\exp\!\left(-M I_{J,M}(v_J)-O(Mh)\right).
\]
For the upper bound take $u^-=v_J-(h/2)\mathbf1$. On the cutoff box use the exponential inequality with a maximizer at $u^-$. Its signs agree with the prescribed ones. Adding the probability of leaving the box gives
\[
 \PP_t(\sg_i Z_i>u_i^-\text{ for every }i\in J)
 \le \exp\!\left(-M I_{J,M}(u^-)+O(\ee^{-k})\right)+\ee^{-KM}.
\]

It remains to replace the finite sums by the two error terms. Since $N\le T^2$ eventually, Lemma~\ref{lem:tail} with $\epsilon=1/3$ and Chebyshev's inequality give
\begin{align*}
 \PP_t\!\left(\max_{i\in J}
 \frac{|F_i(t^2)-S_{i,N}(t)|}{V_i(M)}>h/2\right)
 &\ll h^{-2}\left(M^3\ee^{-A_0M/2}+H^{-\eta/(4+\eta)}+T^{-2/3}\right)\\
 &\ll \ee^{-(\mathcal I_*+2)M}.
\end{align*}
Here $h^{-2}\ll V^2\ll M$, $\log^4(2T)/H\ll_\eta H^{-\eta/(4+\eta)}$ and $M\le c\log_2 H$. Outside this exceptional set, $E_M$ implies each required strict inequality for $F_i$, and those inequalities in turn imply $\sg_i Z_i>u_i^-$ for all $i\in J$. The two exponential errors are negligible since $I_{J,M}(v_J)\to\mathcal I_J(v_J)\le\mathcal I_*$. The Lipschitz bound for $I_{J,M}$ costs $O(Mh)=O(M/V_\C(M))$ in the logarithm. Changing from $t$ to $x=t^2$ costs $O(1)$, proving \eqref{eq:finiteprob}.
\end{proof}

\subsection{Local probabilities at a finite saddle point}\label{sec:saddle}
The cost of moving the mean of a suitable partial sum controls the error in the finite rate approximation. The same argument applies to both dimensions and all choices of signs.

\begin{proof}[Proof of \eqref{eq:refined}--\eqref{eq:opposite} in Theorem~\ref{th:ld}]
Write $d=|J|$, $X=MZ$, $X'=MZ'$, $y=(M\sg_i v_i)_{i\in J}$ and let $\lambda$ be a maximizer in \eqref{eq:finiteI} at $v_J$. Thus $\min_{i\in J}|\lambda_i|\gg1$ and $\norm{\lambda}_\infty\ll1$. Use the two tilted laws of Proposition~\ref{prop:finiteI} with $u_M=v_J$, denoting them by $\PP'_\lambda$ and $\mathbb Q_M$. By \eqref{eq:center}, $\E'_\lambda X'=y$. We retain the finite maximizer throughout.
Set
\[
 \sigma_M^2=\E'_\lambda |X'-y|^2,\qquad
 D_M=1+\sigma_M^2/M,\qquad I_M=I_{J,M}(v_J).
\]
We shall prove that for a constant $C>0$,
\begin{equation}\label{eq:sandwich}
 M^{-d/2}\exp(-MI_M-CD_M)\ll p_J(M)\ll M^{-d/2}\exp(-MI_M).
\end{equation}
In a marginal and in the joint case $(+,+)$ we have $D_M\ll1$. For $(-,+)$ we shall prove $D_M\ll1+(M/V_\D^2)\exp(-c_1/\sqrt q)$. In all cases we shall show that $D_M=o(M/V_\D^2)$, writing $V_i=V_i(M)$.

\paragraph{Fluctuations in the direction of the tilt.}
Write $X'=\sum_{m\le N}X'_m$ as a sum of independent vectors indexed by squarefree $m$. Take missing coordinates to be zero and put
\[
 Y_i^0=M(\log M)^{1-z_i},\qquad
 t_m=\max_{\substack{i\in J\\m\in\sfq_i}}\frac{Mw_i(m)}{V_i(M)}
 =\max_{\substack{i\in J\\m\in\sfq_i}}\left(\frac{Y_i^0}{y_i(m)}\right)^{3/4}.
\]
We omit indices for which the maximum is empty. By \eqref{eq:allscale},
\[
 \#\{m:t_m\ge u\}\ll M u^{-4/3}(1+\log^+(1/u))^{z_\D-1}\qquad(u>0).
\]
Dyadic summation on each side of $1$ gives
\begin{equation}\label{eq:splitmoment}
 \sum_{t_m\le1}t_m^2+\sum_{t_m>1}\log^2(2t_m)\ll M.
\end{equation}
For $t_m\le1$ use $|X'_m|\ll t_m$, where $|\cdot|$ denotes Euclidean norm.

For $t_m>1$, write $T_m(u)=\lambda\cdot X'_m(u)$ and $R_m(u)=\max_w T_m(w)-T_m(u)$. Uniformly in the harmonic cutoff,
\[
 |T_m(u)-T_m(w)|\ll t_m |u-w|^{1/4}
                   \sum_{k\ge1}d(k^2)k^{-5/4}\ll t_m |u-w|^{1/4}.
\]
This follows by bounding the change of a cosine by $O(\min(1,k|u-w|))$. An arc of length $\gg t_m^{-4}$ at a maximum therefore has $R_m\le1$. The tilted density of $U_m$ is proportional to $\ee^{-R_m}$. Consequently
\[
 \PP'_\lambda(R_m>x)\ll\min(1,t_m^4\ee^{-x}),\qquad
 \E'_\lambda R_m^2\ll \log^2(2t_m),
\]
where one may split the tail integral at $4\log t_m+1$.

By independence and \eqref{eq:splitmoment}, for every sign pattern,
\begin{equation}\label{eq:tiltvariance}
 \Var'_\lambda(\lambda\cdot X')\ll M .
\end{equation}
This proves $\sigma_M^2\ll M$ for either marginal. A block with only one nonzero coordinate also satisfies the corresponding coordinate bound, since $|\lambda_i|\gg1$.

\paragraph{The joint positive tilt.}
Suppose that both components of $\lambda$ are positive.
For a common index let $X^\infty_m(u)$ be the vector obtained by restoring all harmonics. Both coordinates are maximal at $u=0$. Indeed, in the notation of Section~\ref{sec:sign}, before averaging at $2$ take $v(2^j)=2-\xi_2$ for $j\ge1$ and keep the other local factors. By \eqref{eq:ratio} the divisor and circle functions are positive multiples of sums of $g(-2du)$ and $g(du)$, respectively, with nonnegative coefficients. The inequality $g(x)\le g(0)$ is proved independently in Section~\ref{sec:periodic}.

For $t_m>1$ we have $m\ll M^2$ by $y_i(m)\gg m^{1/2}$, and $t_m\ll M$. The tail estimate $\sum_{k>K_1}d(k^2)k^{-3/2}\ll K_1^{-1/4}$ gives
\[
 \sup_u|X_m^\infty(u)-X'_m(u)|\ll t_m(N/m)^{-1/8}\ll\ee^{-\delta_2 M}
\]
for some $\delta_2>0$. Each loss $X^\infty_{m,i}(0)-X^\infty_{m,i}(u)$ is nonnegative. Their $\lambda$-weighted sum is at most $R_m(u)+O(\ee^{-\delta_2 M})$, so each loss is $\ll R_m(u)+\ee^{-\delta_2 M}$.
Variance is bounded by the second moment about any fixed point. Applying this with $X^\infty_{m,i}(0)$ for the common blocks with $t_m>1$ and using \eqref{eq:splitmoment} gives $\sigma_M^2\ll M$.

\paragraph{Arbitrary joint signs.}
Put $B=M/V_\D$ and $W=B^2/M=\sqrt M/(\log M)^{2a_\D}$. We have $\log M=o(W)$ and $W=o(\sqrt M)$. We first prove $\Var'_\lambda X'_\D=o(B^2)$. Fix a common squarefree index $m$ and put
\[
 f(u)=\sg_\C G_\C(u,\xi(m)),\qquad
 g_1(u)=\sg_\D G_\D(u,\xi(m)).
\]
The estimate for the omitted harmonics above gives, uniformly in $u$,
\[
 T_m(u)=a f(u)+b g_1(u)+o_m(1),\qquad
 a=|\lambda_\C|Mw_\C(m)/V_\C,\quad
 b=|\lambda_\D|Mw_\D(m)/V_\D .
\]
Here $b\asymp_m B$, $b=o_m(a)$ and $\log a=o_m(b)$. Let $g_*=\max\{g_1(u):f(u)=\max f\}$ and choose $u_*$ attaining these two values. On $g_1\le g_*-\delta$ the loss in $a f+b g_1$ relative to $u_*$ is at least $b\delta$. On $g_1\ge g_*+\delta$, if this set is nonempty, the loss is at least $a c_{m,\delta}-O_m(b)$ for some $c_{m,\delta}>0$ by compactness. An arc of length $\gg_m a^{-4}$ about $u_*$ incurs only a bounded loss by the same H\"older estimate. Dividing the two exceptional integrals by this lower bound for the normalizing integral proves convergence of $g_1$ to $g_*$ in tilted probability. Its variance tends to zero by boundedness.

For each fixed common $m$ the variance of $X'_{m,\D}/B$ thus tends to zero. For a divisor-only block this follows directly from the bound for $R_m$. The variances are dominated by $O(w_\D(m)^2)$, a summable sequence, with terms beyond $N$ set to zero. Dominated convergence and independence prove the desired estimate. Since $M=o(B^2)$ and $|\lambda_\C|\gg1$, \eqref{eq:tiltvariance} now gives $\Var'_\lambda X'_\C=o(B^2)$ as well. In particular
\[
 D_M=o(W),\qquad D_M^2/M=o(1).
\]

\paragraph{The joint tilt $(-,+)$.}
We next estimate the variance when $\lambda_\D<0<\lambda_\C$. For a common index $m$ write
\[
 L_{i,m}(u)=G_i(0,\xi(m))-G_i(u,\xi(m)),\qquad
 \tau_i=\frac{Mw_i(m)}{V_i},\qquad \frac{\tau_\D}{\tau_\C}=q\,a(\xi(m))\le q/2 .
\]
Let $b(x)=g(0)-g(x)$ with the periodic $g$ of Section~\ref{sec:sign}. By the strict concavity and endpoint estimates in Section~\ref{sec:periodic}, $b$ is positive off the integers and $b(x)\ll\sqrt{\|x\|_{\R/\Z}}$, where the norm denotes distance to the nearest integer. Define the multiplicative function $v_m$ by $v_m(p^j)=2-\xi_p(m)$ for $j\ge1$. As $m$ is common, this is $2$ at inert primes. We retain the actual bit at $2$. Expanding the factors in \eqref{eq:ratio} as divisor sums gives
\[
 \frac{L_{\D,m}(u)}{\kappa_\D}
 =\sum_{n\ge1}\frac{v_m(n)b(-2nu)}{n^{3/2}},\qquad
 \frac{L_{\C,m}(u)}{\kappa_\C}
 =\sum_{\substack{n\ge1\\p\mid n\Rightarrow p\equiv1\ (4)}}
          \frac{v_m(n)b(nu)}{n^{3/2}} .
\]
Put $h=\|u\|_{\R/\Z}>0$, $x=1/h$ and
$P_m(x)=\prod_{p\le x,\ p\equiv1\ (4)}(1+v_m(p)/p)$.
We claim that uniformly in $m$,
\begin{equation}\label{eq:drop}
 \begin{aligned}
  L_{\D,m}(u)&\ll\sqrt h\,\log(2x)P_m(x)\ll\sqrt h\,\log^2(2x),\\
  L_{\C,m}(u)&\gg\sqrt h\,P_m(x)/\log(2x).
 \end{aligned}
\end{equation}
For the first bound, split the sum at $x$. Since $v_m(n)\le d(n)$, it is
\[
 \ll \sqrt h\sum_{n\le x}\frac{v_m(n)}n+
             \sum_{n>x}\frac{d(n)}{n^{3/2}}
 \ll \sqrt h\left(\prod_{p\le x}\left(1+\frac{v_m(p)}{p-1}\right)+\log(2x)\right).
\]
At split primes the ratio of the factor here to $1+v_m(p)/p$ is $1+O(p^{-2})$. By Mertens' theorem in the two reduced classes modulo $4$, the product over inert primes and $P_m(x)$ are each $O(\log(2x))$.

For the lower bound suppose first that $x$ is large. Take squarefree $r$ supported on split primes up to $x^{1/32}$, initially without a size restriction. Their total weight $v_m(r)/r$ is $P_m(x^{1/32})\gg P_m(x)$, since the intervening product is bounded by Mertens' theorem. Under the corresponding probability measure,
\[
 \E\log r\le 2\sum_{p\le x^{1/32}}\frac{\log p}{p}
 \le \tfrac1{16}\log x+O(1).
\]
Thus $r\le x^{1/4}$ retains a positive proportion of the weight. For each such $r$ the prime number theorem modulo $4$ gives $\gg x/(r\log x)$ split primes $p$ in $[x/(4r),x/(3r)]$, uniformly since $x/r\ge x^{3/4}$. Each $n=rp$ occurs once, as $p$ is its largest prime factor. Here $v_m(n)\ge v_m(r)$ and $nu$ modulo one lies in $[1/4,1/3]\cup[2/3,3/4]$, so $b(nu)\gg1$. The contribution is
\[
 \gg \frac{x^{-1/2}}{\log x}\sum_{r\le x^{1/4}}^{*}\frac{v_m(r)}r
 \gg \sqrt h\,P_m(x)/\log x ,
\]
where the star denotes the preceding restrictions. For bounded $x\ge2$ the term $n=1$ suffices by compactness. This proves \eqref{eq:drop}.

Write $T_m^\infty=\lambda\cdot X_m^\infty$ and suppose $t_m>1$. For $h\ge\exp(-\delta_1/\sqrt q)$ we have
\[
 \frac{|\lambda_\D|\tau_\D L_{\D,m}(u)}
      {\lambda_\C\tau_\C L_{\C,m}(u)}
 \ll q\log^2(2x)\le (\delta_1+\sqrt q\log2)^2 .
\]
Choose $\delta_1>0$ sufficiently small and then $M$ sufficiently large to make the ratio at most $1/2$. It follows that
\[
 \begin{aligned}
 |\lambda_\D|\tau_\D L_{\D,m}(u)
 &\le \lambda_\C\tau_\C L_{\C,m}(u)-|\lambda_\D|\tau_\D L_{\D,m}(u)\\
 &=T_m^\infty(0)-T_m^\infty(u)\le R_m(u)+O(\ee^{-\delta_2M}).
 \end{aligned}
\]
The last step uses the uniform truncation estimate for $t_m>1$ and $T_m(0)\le\max T_m$. For $0<h<\exp(-\delta_1/\sqrt q)$, \eqref{eq:drop} gives $L_{\D,m}(u)\ll\exp(-\delta_3/\sqrt q)$ for some $\delta_3>0$. At $h=0$ the loss vanishes. Consequently, for every $u$,
\[
 |X'_{m,\D}(u)-X^\infty_{m,\D}(0)|
 \ll R_m(u)+\ee^{-\delta_2M}+B w_\D(m)\ee^{-\delta_3/\sqrt q}.
\]
Take second moments and sum, using \eqref{eq:splitmoment} and $\sum_m w_\D(m)^2<\infty$. The small blocks and the divisor-only blocks together contribute $O(M)$. Hence
\[
 \Var'_\lambda X'_\D\ll M+B^2\ee^{-2\delta_3/\sqrt q}.
\]
As $|\lambda_\C|\gg1$, \eqref{eq:tiltvariance} gives the same bound for the circle variance. This proves $D_M\ll1+W\exp(-c_1/\sqrt q)$ for some $c_1>0$.

\paragraph{A sum of bounded blocks.}
Write $X'=S+Q$ where $S$ is the sum of the blocks in the following sets, taking the set for $i$ only when $i\in J$.
\[
 \{m\in\sfq_\D:3\mid m,\ 1\le y_\D(m)/Y_\D^0\le2\},\qquad
 \{m\in\sfq_\C:1\le y_\C(m)/Y_\C^0\le2\}.
\]
They are disjoint, have $\asymp M$ elements each by Lemma~\ref{lem:count}, and lie below $N$ for large $M$. Every selected vector is bounded. In the first set the circle coordinate vanishes. In the second, the divisor amplitude, when present, is $O(q)$.

Put $S_0=S-\E'_\lambda S$ and $\ell(s)=\log\E'_\lambda\ee^{s\cdot S_0}$. Write $\PP_s^*$ for the law of the selected blocks with density $\exp(s\cdot S_0-\ell(s))$ relative to $\PP'_\lambda$. For $|s|\le1$,
\begin{equation}\label{eq:cov}
 c_2 M|w|^2\le w^\top\Sigma_s w\le C_2M|w|^2,\qquad
 \Sigma_s=\nabla^2\ell(s),\quad w\in\R^d.
\end{equation}
The upper bound follows from boundedness and independence. Under the original uniform law the two coordinates of a single block are uncorrelated, since their phases differ by $\pi/2$ at every common frequency. The first harmonic of the designated coordinate has amplitude bounded below. The individual densities under $\PP_s^*$ relative to the uniform law are bounded below uniformly for $|s|\le1$. Using $\Var U=\inf_a\E(U-a)^2$ for each projection and summing over the selected blocks proves the lower bound.

Let $\phi_s^*(u)$ be the characteristic function of $S_0-\nabla\ell(s)$ under $\PP_s^*$. For a selected block $Y$ and an independent copy $\widetilde Y$, boundedness gives
\[
 |\E_s^*\ee^{\ii u\cdot Y}|^2
 =\E_s^*\cos(u\cdot(Y-\widetilde Y))
 \le 1-c_3\Var_s^*(u\cdot Y)\qquad (|u|\le s_1)
\]
with $s_1>0$ sufficiently small. Multiplication and \eqref{eq:cov} give
$|\phi_s^*(u)|\le\exp(-c_4 M|u|^2)$ in this ball. For bounded $w$ the centered Taylor expansions of the factors give
\[
 \phi_s^*(w/\sqrt M)=
 \exp\!\left(-w^\top\Sigma_s w/(2M)+O_w(M^{-1/2})\right)
\]
uniformly in $s$. Indeed there are $O(M)$ factors with uniformly bounded third moments.

Choose $0<\theta<1$ with $4\theta\sqrt d<s_1$, shrinking $s_1$ first if required by the complex moment comparison below. Let $\operatorname{sinc}_0 x=\sin(x)/x$, with value $1$ at zero. Define
\[
 P_0(u)=\prod_{i=1}^d \operatorname{sinc}_0^4(\theta u_i),\qquad
 P_1(u)=(1-|u|^2/A^2)P_0(u).
\]
Both are integrable with Fourier transforms supported in $|u|\le s_1$, by convolution of interval indicators and differentiation. Fix $A$ large enough that $\int P_1>0$, possible since $\int |u|^2P_0(u)\diff u<\infty$. With the Fourier convention of Section~\ref{sec:count}, inversion, the substitution $u=w/\sqrt M$ and the Gaussian bound above give
\[
 \E_s^*P_1(S_0-\nabla\ell(s))=
 \frac{\int_{\R^d}P_1(v)\diff v+o(1)}{(2\pi)^{d/2}\sqrt{\det\Sigma_s}}\gg M^{-d/2}.
\]
The error is uniform by \eqref{eq:cov}, first restricting $w$ to a fixed ball and then bounding the tails. As $P_1\le\mathbf1_{|u|\le A}$, this is a lower bound for the probability of the corresponding ball.

\paragraph{Moving the conditional mean.}
For $|z|\le\sqrt M$ we claim
\begin{equation}\label{eq:moved}
 \PP'_\lambda(|X'-y-z|\le A)\gg M^{-d/2}\exp(-C_3D_M).
\end{equation}
By independence, $\E'_\lambda|Q-\E'_\lambda Q|^2\le\sigma_M^2$. Condition on $Q$ with $|Q-\E'_\lambda Q|\le\sqrt2\,\sigma_M$, a set of probability at least $1/2$. We require $S_0$ to be near $h=z-(Q-\E'_\lambda Q)$. Then $|h|^2\le2M+4\sigma_M^2\le4MD_M$ and $|h|=o(M)$. The minimum of $\ell(s)-s\cdot h$ on $|s|\le1$ occurs in the interior, since $\ell(0)=0$, $\nabla\ell(0)=0$ and the boundary values are at least $c_2M/2-|h|$. At this minimum,
\[
 \nabla\ell(s)=h,\qquad |s|\ll |h|/M,\qquad
 0\le s\cdot h-\ell(s)\ll |h|^2/M\ll D_M .
\]
On $|S_0-h|\le A$, the density for removing this additional tilt is at least $\exp(\ell(s)-s\cdot h-A|s|)$. The ball estimate for $S_0$ and averaging over $Q$ give \eqref{eq:moved}.

\paragraph{Transfer of local probabilities.}
Let $\phi(u)=\E'_\lambda\ee^{\ii u\cdot(X'-y)}$. Independence and the bound for $\phi_0^*$ give $|\phi(u)|\le\exp(-c_4M|u|^2)$ for $|u|\le s_1$.
The proof of Lemma~\ref{lem:trim} gives, for $|s|\le s_1$ after reducing $s_1$ if necessary,
\[
 \E_t\!\left[\ee^{(\lambda+\ii s)\cdot X}\mathbf1_{\norm Z_\infty\le R}\right]
   =\E\ee^{(\lambda+\ii s)\cdot X'}+O(\ee^{-k}).
\]
In fact $|\lambda_i+\ii s_i|\le\Lambda_0$ suffices for the absolute Taylor and coefficient bounds. The modulus of the exponential outside the model box uses only its real parameter $\lambda$. Divide by the real normalizing integrals, using $\E\ee^{\lambda\cdot X'}\ge1$ and \eqref{eq:trim}. This gives
\[
 \E_{\mathbb Q_M}\ee^{\ii s\cdot(X-y)}=\phi(s)+O(\ee^{-k}).
\]
Since $P_0$ is bounded below by a positive constant on $[-1,1]^d$, Fourier inversion and the last two bounds give
\begin{equation}\label{eq:upperbox}
 \sup_{v\in\R^d}\mathbb Q_M(X-y\in v+[0,1]^d)\ll M^{-d/2}.
\end{equation}

With $\theta,A$ and the constants in \eqref{eq:moved} now fixed, take $n=\lceil L_0 D_M\rceil$ with $L_0$ a sufficiently large fixed constant. Put $z_i=4n\sg_i/\theta$. We have $|z|=o(\sqrt M)$, so \eqref{eq:moved} applies with constants independent of $L_0$. Consider the kernel
\[
 K_n(u)=\prod_{i=1}^d \operatorname{sinc}_0^{2n}(\theta u_i/n).
\]
This is the characteristic function of the sum of $2n$ independent uniform vectors on $[-\theta/n,\theta/n]^d$. Their sum is supported in the comparison ball. Integrating the characteristic function comparison against this probability measure, including the phase of the translate, gives
\[
 \E_{\mathbb Q_M}K_n(X-y-z)
 =\E'_\lambda K_n(X'-y-z)+O(\ee^{-k})
 \gg M^{-d/2}\exp(-C_3D_M).
\]
Indeed $K_n\ge1/2$ on $|u|\le A$ once $L_0$ is large enough, by the expansion at zero. The transfer error is negligible since $D_M=o(M)$.

When $\norm u_\infty>2n/\theta$, at least one sinc factor has absolute value at most $1/2$. Thus on this set
\[
 K_n(u)\le 4^{1-n}\prod_i\operatorname{sinc}_0^2(\theta u_i/n).
\]
The expectation of this upper bound under $\mathbb Q_M$ at $u=X-y-z$ is $\ll 4^{1-n}n^d M^{-d/2}$ by \eqref{eq:upperbox}, since
$\sum_{j\in\Z}\sup_{j\le x\le j+1}\operatorname{sinc}_0^2(\theta x/n)\ll_\theta n$.
Since $n^d4^{-n}\ll 2^{-n}$, the ratio of this bound to the lower bound for the full kernel is at most
\[
 C\,2^{-n}\ee^{C_3D_M}\le C\exp\big(-(L_0\log 2-C_3)D_M\big)
\]
with $C$ independent of $L_0$. We first choose $L_0$ large enough for the lower bound on $|u|\le A$ and for the last expression to be at most $1/2$ whenever $D_M\ge1$. We then let $M$ tend to infinity. This also covers bounded $D_M$. Since $0\le K_n\le1$, we obtain
\[
 \mathbb Q_M\!\left(2n/\theta\le\sg_i(X_i-y_i)\le6n/\theta
               \text{ for all }i\in J\right)
 \gg M^{-d/2}\exp(-C_3D_M).
\]

\paragraph{Returning to the original measure.}
Write $\xi_i=\sg_i(X_i-y_i)$. On the cutoff box the factor for returning to $\PP_t$ is
\[
 \mathcal L_{J,M}(\lambda)\ee^{-\lambda\cdot X}
 =\exp\left(-M I_{J,M}(v_J)-\sum_{i\in J}|\lambda_i|\xi_i+O(\ee^{-k})\right).
\]
The preceding box gives the lower estimate for $\PP_t(\xi_i\ge2,\ i\in J)$ in \eqref{eq:sandwich}, since $n\ll D_M$. For $\PP_t(\xi_i>-1,\ i\in J)$, sum \eqref{eq:upperbox} with the exponential factor over unit boxes starting at $-1$ in each signed coordinate. The geometric sums are bounded since $\min_i|\lambda_i|\gg1$. Off the cutoff box the probability is at most $\ee^{-KM}$.

Finally, the probability that $F_i(t^2)/V_i$ differs from $Z_i$ by more than $1/M$ for some $i\in J$ is $\ll\ee^{-(\mathcal I_*+2)M}$, as in Proposition~\ref{prop:finiteI} with the factor $M^2$ in the mean square estimate. Outside this exceptional set, $\xi_i\ge2$ suffices for the required strict inequality, which in turn implies $\xi_i>-1$. Both errors are negligible since $I_M\to\mathcal I_J(v_J)$ and $D_M=o(M)$. Changing to $x=t^2$ proves \eqref{eq:sandwich}. The bounds on $D_M$ and $\log M=o(W)$ give \eqref{eq:refined} and \eqref{eq:allsigns}. For $(-,+)$ insert the quantitative bound on $D_M$ directly into \eqref{eq:sandwich} to obtain \eqref{eq:opposite}.
\end{proof}

\subsection{The joint probability and its marginals}\label{sec:jointopt}
\begin{proof}[Proof of \eqref{eq:ld} and \eqref{eq:ratioLD} in Theorem~\ref{th:ld}]
Dividing \eqref{eq:finiteprob} by $M$ and using $I_{J,M}(v_J)\to\mathcal I_J(v_J)$ gives \eqref{eq:ld}. To prove \eqref{eq:ratioLD} we keep all three finite optima. Put
\[
 \mathcal D_M(\lambda)=f_{\D\C,M}(\lambda)
             -f_{\D,M}(\lambda_\D)-f_{\C,M}(\lambda_\C).
\]
Let $\lambda^{\rm joint}$ maximize the joint objective in \eqref{eq:finiteI} at $v$, and let $\lambda^{\rm sep}$ be the pair of marginal maximizers at $v_\D,v_\C$. Both belong to the same product $\mathcal R_\D\times \mathcal R_\C$. Evaluating each objective at the other maximizer gives
\[
 \mathcal D_M(\lambda^{\rm joint})
 \le I_{\D,M}(v_\D)+I_{\C,M}(v_\C)-I_{\D\C,M}(v)
 \le \mathcal D_M(\lambda^{\rm sep}).
\]
Both optimizing vectors tend to $\lambda^*$. By \eqref{eq:cross} and the continuity of $\Psi$, the two bounds are $q\Psi(\lambda^*)+o(q)$. Applying \eqref{eq:finiteprob} three times and using $M/V_\C(M)=o(Mq)$ proves \eqref{eq:ratioLD}. This cancellation requires no estimate for the speed of convergence of either marginal in \eqref{eq:mgf}.
\end{proof}

For clarity, consider the effect of replacing the finite rates by their limits for $(+,+)$. Put $E_J=M(I_{J,M}(v_J)-\mathcal I_J(v_J))$. The limiting rates add, so the preceding comparison gives
\[
 E_\D+E_\C-E_{\D\C}=Mq\Psi(\lambda^*)+o(Mq).
\]
Since $\Psi(\lambda^*)>0$ by Section~\ref{sec:sign}, we have
$\max_J|E_J|\ge(\Psi(\lambda^*)/3+o(1))Mq$. This exceeds any fixed multiple of $\log M$ for large $M$. The argument concerns the three rates together and does not single out a marginal.

\section{The sign of the interaction coefficient}\label{sec:sign}
It remains to prove the two bounds for $\Psi(1,\pm1)$ in Theorem~\ref{th:ld} and deduce \eqref{eq:ratioSign}. The identity $\int_0^1G_\D G_\C\diff u=0$ cancels the linear term in the numerator of \eqref{eq:Psi}. We estimate the full tilted mean. For the positive circle tilt our estimates are uniform in the divisibility pattern at the split primes. For the negative tilt we will also use its probability law.

\subsection{Averaging at the prime two}
Write $s=3/2$, $\kappa_\D=1/(\pi\sqrt2)$, $\kappa_\C=1/\pi$. Fix all the bits $\xi_p$ at split primes $p\equiv1\bmod 4$ in the law $\nu_\C$. The inert bits vanish. For $p^j$, $j\ge1$, let $v(p^j)=2-\xi_p$ at split primes, $2$ at inert primes, and $3/2$ at $2$. Extend $v$ multiplicatively with $v(1)=1$. Let $v_+(d)$ equal $v(d)$ on products of split primes, including $1$, and zero elsewhere. With periodic arguments put
\[
 g(x)=\sum_{n\ge1}\frac{\cos(2\pi nx+\pi/4)}{n^s},\quad
 C(u)=\sum_{d\ge1}\frac{v_+(d)}{d^s}g(du),\quad
 D(u)=\sum_{d\ge1}\frac{v(d)}{d^s}g(-2du).
\]
All three series converge absolutely and uniformly. Here $C$ and $D$ are periodic functions. Since $\nu_\C(\xi_2=1)=1/3$,
\[
 G_\C=\kappa_\C C,\qquad
 \E_{\xi_2}[a(\xi)G_\D]=(\kappa_\D/3) D,\qquad a=(1+\xi_2)/4 .
\]
Indeed $\E_{\xi_2}a=1/3$, and under the probability law with density $3a$ the bit at $2$ takes both values with probability $1/2$. At a prime power $p^j$ the divisor sum of $v$ is $1+jv(p)$. This gives precisely the weighted average of the divisor factor in \eqref{eq:ratio}, including $1+3j/2$ at $2$. For $v_+$ the corresponding factors are $1+jv(p)$ at split primes and $1$ elsewhere. The reflection in $g(-2du)$ accounts for the phase $-\pi/4$.

We write $L(u)=C(0)-C(u)$ for the decrease from the maximum. This function is distinct from the interval parameter $L$ of \eqref{eq:window}. Put
\[
 F(r)=\frac{\int_0^1 D(u)\ee^{-L(u)/r^3}\diff u}{\int_0^1\ee^{-L(u)/r^3}\diff u}.
\]
The denominator of the quotient in \eqref{eq:Psi} is independent of $\xi_2$. On setting $y=\kappa_\C^{4/3}r^4$ we have $\kappa_\C y^{-3/4}=r^{-3}$ and $y^{-3/4}\diff y=4\kappa_\C^{1/3}\diff r$. Absolute convergence in \eqref{eq:Psi} therefore gives
\begin{equation}
 \Psi(1,1)=\tfrac43 c_\C\kappa_\D\kappa_\C^{1/3}
   \E_{\rm split}\int_0^\infty F(r)\diff r .
 \label{eq:signintegral}
\end{equation}
Here $\E_{\rm split}$ averages over the remaining split bits. We will prove that
\[
 \int_0^\infty F(r)\diff r>1.4738875
\]
uniformly in those bits. For the other sign we shall first average over all split primes except $5,13,17$.

\subsection{Bounds for the periodic kernel}\label{sec:periodic}
Write $g_0=g(0)=\zeta(3/2)/\sqrt2$, $B(x)=g_0-g(x)$, $k=2\sqrt2\pi$. By the Fourier expansion of the Hurwitz zeta function, for $0<x\le1$,
\[
 g(x)=-k\zeta(-1/2,x),\quad B(x)=k\sqrt{x}-J(x),\quad
 J(x)=-g_0-k\zeta(-1/2,1+x).
\]
We use \cite[25.11.3, 25.11.9 and 25.11.17]{DLMF}. The identities extend to $0$ by continuity from the right. We have $J(0)=0$, $J(1)=k$,
\[
 J'(x)=-\tfrac{k}{2}\zeta(1/2,1+x),\qquad
 J''(x)=\tfrac{k}{4}\zeta(3/2,1+x),\quad
 J'''(x)=-\tfrac{3k}{8}\zeta(5/2,1+x).
\]
Thus $B$ is strictly concave on $[0,1]$ and nonnegative there. The following rational bounds, including all rounded constants below, are used by the certificate.
\[
\begin{array}{cc}
 1.846<g_0<1.848 & 8.885<k<8.886\\
 6.48<J'(0)<6.50 &10.92<J'(1)<10.95\\
 3.56<J''(x)<5.82 & J''(0)>5.8,\quad -4.5<J'''(x)<0
\end{array}
\]
Taylor's formula at the two endpoints and the chord bound $J(x)\le kx$ give, with $z=1-x$,
\begin{align*}
 B(x)&\ge\max\left\{\begin{array}{l}
 8.885(\sqrt{x}-x),\\
 8.885\sqrt{x}-6.50x-2.91x^2,\\
 8.886(\sqrt{x}-1)+10.92z-2.91z^2
 \end{array}\right.\\[2pt]
 B(x)&\le\min\left\{\begin{array}{l}
 8.886\sqrt{x}-6.48x-2.90x^2+0.75x^3,\\
 8.885(\sqrt{x}-1)+10.95z-1.78z^2 .
 \end{array}\right.
\end{align*}
Here the braces denote the maximum or minimum of the listed expressions. The derivative bounds give $B'(0.24)>0$ and $B'(0.31)<0$, using $J'(x)\ge 6.48+5.8x-2.25x^2$ for the second inequality. The first upper polynomial in $\sqrt x$ is concave as a function of $x$ on that interval. Its tangent at $0.30$ has positive slope and value below $2.69$ at $0.31$. Hence
\[
 0\le B(x)\le2.69,\qquad -0.85\le g(x)\le1.848 .
\]
For $x\ge0$, $B(-x)\le\min(8x,3)$ follows from periodicity and the tangent bound at $1$.

\paragraph{Checking the zeta values.}
For real $s'>0$, $s'\ne1$, and any integer $n\ge1$, the quantity
\[
 \zeta(s')-\sum_{j=1}^n j^{-s'}-\frac{n^{1-s'}}{s'-1}+\tfrac12 n^{-s'}
\]
lies in $[0,s'n^{-s'-1}/8]$. Indeed the trapezoidal error for $f(x)=x^{-s'}$ on $[j,j+1]$ is the integral of $f''(x)(x-j)(j+1-x)/2$. Sum over $j\ge n$, using the regularized limit of the partial sums when $0<s'<1$. The bound follows from $\int_n^\infty f''(x)\diff x=s'n^{-s'-1}$. For the estimates above use $s'\in\{1/2,3/2,5/2,3\}$ and $n=1024$. The script bounds the powers by integer square roots and $\pi$ by Machin's identity with alternating sums.

\subsection{Euler products and a common tail estimate}\label{sec:psitails}
Let $v^*$ and $v_+^*$ be the respective maxima of $v$ and $v_+$ obtained by setting every split bit to zero. Write $\chi=\chi_4$ and $\tau=2^{-s}$, $s=3/2$. Multiplying the local geometric series gives
\[
 \sum_d\frac{v^*(d)}{d^s}
 =\frac{\zeta(s)^2(1+\tau/2)}{\zeta(2s)(1+\tau)}<4.937,\qquad
 \sum_d\frac{v_+^*(d)}{d^s}
 =\frac{\zeta(s)L(s,\chi)}{\zeta(2s)(1+\tau)}<1.3882 .
\]
The first $3001$ terms of the alternating series for $L(s,\chi)$ give an upper bound. Consequently $D\ge-4.2$, $D<9.13$ and $-1.18<C<2.58$. On the unit interval,
\[
 \int D=\int C=\int DC=0 .
\]
The first two identities follow by centering, and the third follows from the phase difference $\pi/2$ at each shared frequency.

\paragraph{The quadratic term of the numerator.}
A lower bound for the quadratic term improves the estimate at infinity. Put
\[
 a_k=k^{-3/2}\sum_{d\mid k}v_+(d),\qquad b_n=n^{-3/2}\sum_{d\mid n}v(d).
\]
In the cosine expansions of $C$ and $D$, these coefficients correspond to frequencies $k$ and $2n$ and phases $\pi/4$ and $-\pi/4$, respectively. Absolute convergence permits termwise integration. The two differences of frequencies contribute with phase cosine $\cos(\pi/4)$, and the sum contributes with $\cos(3\pi/4)$. Thus
\begin{equation}\label{eq:mixed}
 \int_0^1 DC^2\diff u
 =\frac{\sqrt2}{8}\sum_{n\ge1} b_n
 \left(2\sum_{k\ge1}a_ka_{k+2n}
       -\sum_{1\le k<2n}a_ka_{2n-k}\right).
\end{equation}

For the positive part retain $n,k\le256$ and set every split bit to one. For the subtracted part with $n\le256$ keep all $k<2n$ and set the split bits to zero. These choices minimize and maximize every relevant coefficient, respectively. With $W_0=10^{10}$ replace a coefficient $h/j^{3/2}$ by the integer
\[
 \left\lfloor\sqrt{\left\lfloor
       \frac{(2W_0h)^2}{4j^3}\right\rfloor}\right\rfloor
\]
for a lower bound in units of $1/W_0$ and add one for the upper bound. Here $2h$ is integral. Write $A_k^-,B_n^-$ for the lower integers and $A_k^+,B_n^+$ for the upper ones. The two finite sums are
\begin{align*}
 2\sum_{n,k\le256}B_n^- A_k^- A_{k+2n}^-
   &=1481881734123248428519398799660,\\
 \sum_{n\le256}B_n^+\sum_{k<2n}A_k^+ A_{2n-k}^+
   &=2397972177264474926206106200969 .
\end{align*}
For the remaining negative terms we use $b_n\le6/n$. Indeed the prime power factors of $n b_n$ are $(1+jv(p))/p^{j/2}$. At $p=2,3,5,7$ their maxima for $j\ge1$ are at most $2,3/\sqrt3,3/\sqrt5,3/\sqrt7$, respectively, as follows by taking successive ratios. The product of these bounds is $54/\sqrt{105}<6$, and each factor at $p\ge11$ is at most one.
Let $a_k^*$ denote $a_k$ with all split bits set to zero. We have
\[
 \sum_{k\ge1}a_k^*<1.3882\,\zeta(3/2)<3.628,\qquad
 \sum_{k\le256}a_k^*\ge W_0^{-1}\sum_{k\le256}(A_k^+-1)>3.215.
\]
If $k+l=2n$ and $n>256$, at least one of $k,l$ exceeds $256$. Each ordered pair determines at most one such $n$. Majorizing all terms by the same maximal sequence, we bound the subtracted tail by
\[
 \frac6{257}\left\{\left(\sum_{k\ge1}a_k^*\right)^2
                  -\left(\sum_{k\le256}a_k^*\right)^2\right\}.
\]
Writing $P_0,N_0$ for the positive and subtracted integer sums above divided by $W_0^3$, we deduce from \eqref{eq:mixed} that
\begin{equation}\label{eq:mixedlower}
 \int_0^1 DC^2\diff u
 \ge\frac{\sqrt2}{8}\left(P_0-N_0-\frac6{257}(3.628^2-3.215^2)\right)>-0.174 .
\end{equation}

By Parseval, $b_n\le6/n$ and a finite sum,
\[
 \|D\|_2^2\le \frac12\sum_{n\le1024}
 \frac{(\sum_{d\mid n}v^*(d))^2}{n^3}+\frac{18}{1024}<1.28^2.
\]
This estimate also holds for $D^*$, the function $D$ with all split bits zero.

\paragraph{Integrating the two tails.}
For $\sigma=\pm1$ put $t=r^{-3}$ and
\[
 F_\sigma(r)=\frac{\int_0^1 D(u)\ee^{\sigma t C(u)}\diff u}
                  {\int_0^1\ee^{\sigma t C(u)}\diff u}.
\]
Thus $F_+=F$. Put $A=1.88$, $z=(C-0.70)/A$ and $v=At/2=0.94t$. Then $|z|\le1$. For the Chebyshev polynomials $T_j(\cos\theta)=\cos(j\theta)$, expansion of $\exp(\sigma v\ee^{\ii\theta})\exp(\sigma v\ee^{-\ii\theta})$ gives the absolutely convergent series
\[
 \ee^{\sigma t C}=\ee^{0.70\sigma t}
 \left(B_0(v)+2\sum_{j\ge1}\sigma^jB_j(v)T_j(z)\right),\quad
 B_j(v)=\sum_{\ell\ge0}\frac{v^{j+2\ell}}{\ell!(j+\ell)!}
 \le\frac{v^j}{j!}\ee^{v^2/(j+1)}.
\]
The terms of degrees $0,1$ disappear upon integration against $D$, and
$\int DT_2(z)=2A^{-2}\int DC^2$. For $j\ge3$, $|\int DT_j(z)|\le1.28$ by Cauchy--Schwarz. The denominator of $F_\sigma$ is at least one by Jensen's inequality. In particular $F_\sigma(r)=O(r^{-6})$ uniformly, and for $v<4$ the geometric bound on the terms with $j\ge3$ and \eqref{eq:mixedlower} give
\[
 F_\sigma(r)\ge-\ee^{0.70\sigma t}
 \left(\frac{0.174}{2}t^2\ee^{v^2/3}
          +\frac{2(1.28)}{6}v^3\frac{\ee^{v^2/4}}{1-v/4}\right).
\]
We choose the starting point $b$ separately for each sign. Put $T_b=b^{-3}$ and
\[
 f_2(t)=\exp(0.70\sigma t+v^2/3),\qquad
 f_3(t)=\frac{\exp(0.70\sigma t+v^2/4)}{1-v/4}.
\]
Both functions have convex logarithms for $0\le t\le T_b$ in the following two cases. The last two columns give upper bounds $L_j$ for $f_j(T_b)$.
\[
\begin{array}{crrr}
\toprule
 \sigma&b&L_2&L_3\\\midrule
 +1&16/15&2.175&2.566\\
 -1&1.35&0.80&0.87\\\bottomrule
\end{array}
\]
For a positive exponential argument $x$, bound the remainder after degree $12$ by $x^{13}/(13!(1-x/14))$. For a negative argument use the even Taylor polynomial of degree $12$ as an upper bound. By convexity,
$f_j(t)\le1+(L_j-1)t/T_b$. Since $t/T_b=(b/r)^3$, integration yields
\[
 -\int_b^\infty F_\sigma(r)\diff r\le
 \frac{0.174}{10b^5}\left(1+\frac{5(L_2-1)}8\right)
 +\frac{2(1.28)(0.94)^3}{48b^8}\left(1+\frac{8(L_3-1)}{11}\right).
\]
In particular, uniformly in the split bits,
\begin{equation}\label{eq:twotails}
 \int_{16/15}^\infty F_+(r)\diff r>-0.07840,\qquad
 \int_{1.35}^\infty F_-(r)\diff r>-0.00704 .
\end{equation}

\paragraph{A lower bound for the normalizing integral.}
The prime power factors give $v_+(d)\le\sum_{e\mid d}\chi(e)$ by multiplicativity. Thus
\[
 \sum_{d\le X}v_+(d)\le\sum_{e\le X}\chi(e)\lfloor X/e\rfloor\le X
\]
by the alternating odd terms. Partial summation with the decreasing function $z^{-3/2}\min(8zx,3)$ gives
\[
 L(-x)\le\int_0^\infty z^{-3/2}\min(8zx,3)\diff z
 =4\sqrt{24x}<20\sqrt{x}\qquad (x>0).
\]
For $t\ge1000$ we integrate over the full period, using $u=1-x$, to obtain
\begin{equation}\label{eq:normalizer}
 Z(t):=\int_0^1\ee^{-tL(u)}\diff u
 \ge\int_0^1\ee^{-20t\sqrt x}\diff x
 =\frac{1-(1+20t)\ee^{-20t}}{200t^2}
 \ge\frac1{201t^2}.
\end{equation}
For the last inequality use the decrease of $(1+y)\ee^{-y}$ for $y\ge20000$ and $\ee^y\ge y^2/2$.

\subsection{Bounds for the tilted mean}\label{sec:psigrid}
We use the same partition of the period for two estimates. On $0<r\le0.10$ we bound the contribution from arcs where $D$ may fall below a prescribed level. On $0.10\le r\le16/15$ we minimize the quotient defining $F(r)$ over simultaneous bounds for the weights of the arcs.

\paragraph{Bounds on the unit circle.}
Set $N=8000$, $P=2N^2$ and $K=10000$. The nodes $j^2/P$ for $0\le j\le N$ and their reflections about $1/2$ partition $[0,1]$ into $m=16000$ intervals $I_j$. We compute rational numbers $d_j,L_j^-,L_j^+$ such that
\[
 D(u)\ge d_j,\qquad L_j^-\le L(u)\le L_j^+\qquad(u\in I_j).
\]
For $d\le K$ enlarge the images of $I_j$ under $u\mapsto -2du,du$ outwards to the next nodes of the mesh of width $1/(2\cdot10^6)$. We give the node estimates in Section~\ref{sec:positivecheck}. On an interval contained in one period, convexity gives an upper bound for $g$ from the endpoints. For a lower bound use the smaller endpoint unless the interval meets $[0.30,0.305]$, which contains the minimum. In that case take $-0.830$. If the interval crosses a period boundary, use the global bounds $-0.830\le g\le g_0$.

For $D$ multiply the lower bound for $g(-2du)$ by a lower bound for $v(d)d^{-3/2}$ when nonnegative, and by an upper bound otherwise. For $L$ use
\[
 L(u)=\sum_{d\ge1}v_+(d)d^{-3/2}\big(g_0-g(du)\big).
\]
The terms are nonnegative. At each odd split prime power let $v$ range between $1$ and $2$, retaining the other local factors. For either extremal value of $v(d)$ use
$\lfloor\sqrt{\lfloor(2Wv(d))^2/(4d^3)\rfloor}\rfloor$ in units $1/W$, $W=10^8$, for a lower bound, adding one for an upper bound.

To bound the omitted mass subtract the lower approximations to the \emph{maximal} coefficients through $K$ from the corresponding Euler product bound in Section~\ref{sec:psitails}. Multiply these residual bounds by $-0.830$ for $D$ and $2.678$ for the upper bound on $L$. Rounding $d_j,L_j^-$ down and $L_j^+$ up to multiples of $10^{-7}$ gives
\[
 \min_j d_j=-3.3961276,\qquad\min_{j:\,d_j<3} L_j^-=0.0558165 .
\]

\paragraph{The range $0<r\le0.10$.}
For $1\le i\le30$ take $(i-1)/300<r\le i/300$ and $t_i=(300/i)^3$. Choose the levels $c_i'$ so that the integers $100c_i'$ are, in order from left to right and then from top to bottom,
\[
\begin{array}{rrrrrrrrrr}
746&744&741&736&732&726&722&714&710&705\\
698&694&687&680&673&668&662&655&647&640\\
634&628&621&615&610&603&597&591&585&579 .
\end{array}
\]
For each $i$ the program checks $t_iL_j^-\ge2$ whenever $d_j<c_i'$. On these arcs $t^2\ee^{-tL_j^-}$ decreases for $t\ge t_i$. Subtract $c_i'$ from the quotient $F(r)$ and retain only the possible negative contributions to its numerator. By \eqref{eq:normalizer} and $t=r^{-3}\ge t_i$,
\begin{equation}\label{eq:smallplus}
 \begin{aligned}
 F(r)&\ge c_i'-201t^2\sum_{d_j<c_i'}|I_j|(c_i'-d_j)\ee^{-tL_j^-}\\
     &\ge c_i'-201t_i^2\sum_{d_j<c_i'}|I_j|(c_i'-d_j)\ee^{-t_iL_j^-}.
 \end{aligned}
\end{equation}
Only the inequalities just stated are required of the chosen levels.

\paragraph{Minimization over the weights.}
Fix $30\le i\le319$ and put $a=i/300$, $b=(i+1)/300$. For $a\le r\le b$ let
\[
 w_j(r)=\int_{I_j}\ee^{-L(u)/r^3}\diff u .
\]
Choose rational bounds $w_j^-,w_j^+$ by rounding outwards so that
\[
 0\le w_j^-\le |I_j|\ee^{-L_j^+/a^3}
 \le w_j(r)\le |I_j|\ee^{-L_j^-/b^3}\le w_j^+ .
\]
In every case the program checks $\sum_j w_j^->0$. Relabel the intervals so that $d_1\le\cdots\le d_m$. Then
\begin{equation}\label{eq:weightmin}
 \begin{split}
 F(r)&\ge \rho_i:=\min_{w_j^-\le w_j\le w_j^+}
              \frac{\sum_j d_j w_j}{\sum_j w_j}\\
 &=\min_{0\le k\le m}
 \frac{\sum_{j\le k}d_jw_j^++\sum_{j>k}d_jw_j^-}
      {\sum_{j\le k}w_j^++\sum_{j>k}w_j^-}.
 \end{split}
\end{equation}
Indeed, the vector $(w_j(r))_j$ lies in the indicated box. The quotient is continuous there and its denominator is positive. At its minimum we have
\[
 \min_{w_j^-\le w_j\le w_j^+}\sum_j(d_j-\rho_i)w_j=0.
\]
Each term is minimized by taking $w_j^+$ if $d_j<\rho_i$ and $w_j^-$ if $d_j>\rho_i$. Either choice is allowed at equality. Thus some minimizing vector has the form in the second line of \eqref{eq:weightmin}. This argument requires no independence among the weights.

\subsection{Verification of the positive tilt}\label{sec:positivecheck}
The arithmetic for this step is in \texttt{DC\_Interaction.cjs}. All finite decimal bounds are rational. The analytic constants are checked separately in \texttt{DC\_Psi.py}.

\paragraph{An expansion on the entire period.}
In $J(x)$ from Section~\ref{sec:periodic} separate the term with $1+x$ and expand $\zeta(-1/2,2+x)$ at $x=0$. Its Taylor series converges for $|x|<2$, and $J(0)=0$. Hence for $0\le x\le1$,
\[
 J(x)=-k\left(\sqrt{1+x}-1+
   \sum_{j=1}^{32}\binom{1/2}{j}\big(\zeta(j-1/2)-1\big)x^j\right)+E(x).
\]
For $j>32$, $\zeta(j-1/2)-1\le 2^{1/2-j}(1+2/(j-3/2))$ by integral comparison. Summing the geometric majorant gives $|E(x)|<4\cdot10^{-9}$.

Use the trapezoidal estimate of Section~\ref{sec:periodic} with $s'=j-1/2$ and $m=65536$ for $j\le3$, $m=1024$ otherwise. At scale $10^{15}$ each power is truncated by an integer square root. The total error per zeta value is bounded by $(m+2)10^{-15}+s'm^{-s'-1}/8<5\cdot10^{-9}$. The same estimate with $s'=3/2$, and Machin's formula for $\pi$, give
\[
 1.847228<g_0<1.847229,\qquad |k-8.885765876|<10^{-9}.
\]
Evaluate $J$ at multiples of $1/4000$ by Horner's rule at scale $10^{15}$, including the square root, then truncate at scale $10^8$. The total error is below $10^{-7}$, since $\sum_{j\ge1}|\binom{1/2}{j}|=1$ and $|\zeta(j-1/2)-1|<3$. Linear interpolation costs at most $5.82/(8\cdot4000^2)$ more. Round the interpolated value down to a multiple of $10^{-6}$. To form $g=g_0+J-k\sqrt x$, use $1.847228$ for $g_0$ and round $\sqrt x$ down at scale $10^7$, multiply by $8.885766$ and round down at scale $10^6$. The total error in millionths is less than
\[
 1+0.10+0.046+1+0.889+0.125+1<5 .
\]
At $0.30,0.3025,0.305$ the computed integers in millionths are $-829564,-829632,-829585$. Even with the error allowance the middle value is smaller than both others. By convexity the minimum lies in $[0.30,0.305]$. On each half of that interval the secant of the other half, extended across the midpoint, gives a lower bound. Thus $g\ge-0.830$ throughout.

\paragraph{Exponential weights and integer comparisons.}
Put $Q=2048$, $S=10^{60}$. Bound $\exp(-1/Q)$ by its alternating Taylor polynomials of degrees $15$ and $16$, respectively. Starting at $1$, multiply by the respective bounds, rounding outwards at scale $S$ after each multiplication. For $\exp(-t)$ round $Qt$ up for a lower bound and down for an upper bound. At indices at least $112Q$ use zero below and the last upper bound above. For $L_j^\pm=h/10^7$ at $r=i/300$ the unrounded index is $27648h/(5i^3)$. Include the length of the arc in each weight.

For the last line of \eqref{eq:smallplus} use the upper bounds on the exponentials. Let $m_i$ be the floor of $10^5$ times the resulting rational lower bound. Then
\[
 \sum_{i=1}^{30}m_i=19934707,\qquad
 \int_0^{0.10}F(r)\diff r\ge\frac{19934707}{30000000}.
\]

In the increasing order of the $d_j$, start with all lower weights. Change the next weight to its upper endpoint as long as its $d_j$ is below the current quotient. Each change decreases the quotient, leaving it above that $d_j$. Thus the stopping rule gives a minimizing vector by \eqref{eq:weightmin}. For $n_i=\lfloor10^5\rho_i\rfloor$ put
\[
 H_i(x)=\sum_j\min\{(d_j-x)w_j^-,(d_j-x)w_j^+\}.
\]
Since $H_i(x)\ge0$ exactly when $x\le\rho_i$, we also check the two inequalities
$H_i(n_i/10^5)\ge0$ and $H_i((n_i+1)/10^5)<0$ directly, using integer arithmetic. The $290$ intervals give
\[
 \sum_{i=30}^{319} n_i=26633918,\qquad
 \int_{0.10}^{16/15}F(r)\diff r\ge \frac{26633918}{30000000}.
\]
In the arc sums all integers represented in binary64 have absolute value less than $2^{53}$, since the absolute sums are at most
$1.85\cdot10^6(4.937\cdot10^8+10^4)$ for $D$ and
$2.679\cdot10^6(1.3882\cdot10^8+10^4)$ for $L$. Square roots are checked by squaring. The integer divisions are justified as in Section~\ref{sec:negmid}. The exponential products and quotient comparisons use arbitrary-precision integers.

\paragraph{The positive coefficient.}
Combining the two sums with \eqref{eq:twotails}, for every choice of the split bits we have
\[
 \int_0^\infty F(r)\diff r>
 \frac{19934707+26633918}{30000000}-0.07840=1.4738875 .
\]
Using the lower bound for $c_\C$ in Appendix~\ref{sec:cert} together with $\kappa_\D>0.225$ and $\kappa_\C^{1/3}>0.6827$, we find that the multiplier in \eqref{eq:signintegral} satisfies
\begin{equation}\label{eq:factor}
 C_*:=\tfrac43 c_\C\kappa_\D\kappa_\C^{1/3}
 >\tfrac43(2.15581856)(0.225)(0.6827)=0.4415331992736 .
\end{equation}
Consequently
\[
 \Psi(1,1)>0.4415331992736\cdot1.4738875>0.6507 .
\]

\subsection{The negative circle tilt}\label{sec:negative}

The averaging at $2$ and change of variables in \eqref{eq:signintegral} also give
\begin{equation}\label{eq:minusintegral}
 \Psi(1,-1)=\tfrac43 c_\C\kappa_\D\kappa_\C^{1/3}
                   \E_{\rm split}\int_0^\infty F_-(r)\diff r .
\end{equation}
In particular the change of sign affects the exponential only. We will prove the three estimates
\begin{equation}\label{eq:three}
 \begin{aligned}
  \E_{\rm split}\int_0^{0.30} F_-(r)\diff r &\ge 0.335370,\\
  \E_{\rm split}\int_{0.30}^{1.35} F_-(r)\diff r &>-0.15671377,\\
  \int_{1.35}^\infty F_-(r)\diff r &>-0.00704 .
 \end{aligned}
\end{equation}
The last bound is uniform by Section~\ref{sec:psitails}. For the first two we condition on the bits at $5,13,17$ and index the eight cases by
\[
 k'=\xi_5+2\xi_{13}+4\xi_{17},\qquad
 P_{k'}=\prod_{p\in\{5,13,17\}}\frac{s_0^{\xi_p}p^{1-\xi_p}}{p+s_0}.
\]
At small $r$ we work with $C(u)-C(1/4)$. Every $d$ with $v_+(d)>0$ satisfies $d\equiv1\bmod4$, so each summand is centered at the same phase. We do not assume that $1/4$ minimizes $C$. In the middle range we first compute with every remaining bit set to zero, and estimate the mean change of the quotient when these bits are restored. Details of the integer computations are included below and in \texttt{DC\_Negative.cjs}.

\paragraph{A second enclosure of the periodic kernel.}
For the estimates near $1/4$ we use a second expansion of $g$ on the same mesh. At every node $x=i/N_0$ with $N_0=2000000$ we compute an integer $G_i$ with
\[
 |10^6 g(x)-G_i|\le8.
\]
Here are the construction and the error budget. Set $u=x$ for $x\le1/2$ and $u=x-1$ otherwise. The Taylor series of $-k\zeta(-1/2,1+u)$ for $|u|<1$, with the shift identity of Section~\ref{sec:periodic}, gives
\[
 \begin{aligned}
 g(x)&=P(u)-k\sqrt{x}\,\mathbf1_{\{x\le1/2\}}+R(x),\\
 P(u)&=g_0-k\sum_{n=1}^{20}\binom{1/2}{n}\zeta(n-1/2)u^n,
 \qquad |R(x)|<3\cdot10^{-7}.
 \end{aligned}
\]
Indeed $|\binom{1/2}{n}|<0.01$ for $n\ge21$, and $\zeta(n-1/2)<3$ for $n\ge2$. Also $|P''|\le54$ by using $|\binom{1/2}{n}|\le1/8$ for $n\ge2$ and summing the differentiated geometric series. Linear interpolation on the mesh $1/2000$ thus costs at most $54/(8\cdot2000^2)$.

The trapezoidal bounds of Section~\ref{sec:periodic} apply to every exponent $s'=n-1/2$ here. Use $m=65536$ terms for $n\le3$ and $m=1024$ thereafter, truncating each summand towards zero at scale $10^{14}$ by integer square roots. With the two endpoint corrections the error is at most
\[
 (m+2)10^{-14}+s'm^{-s'-1}/8<5\cdot10^{-9}.
\]
Approximating $k$ and $1/\sqrt2$ by $8.885765876$ and $0.707106781$, each within $10^{-9}$ by Machin's formula and squaring, gives coefficient errors below $10^{-7}$. Horner evaluation at scale $10^{14}$ followed by truncation at scale $10^8$ adds at most $2\cdot10^{-8}$ at each interpolation node. The interpolation result is rounded down in units of $10^{-6}$. For the square-root term use $\lfloor10^7\sqrt x\rfloor/10^7$, multiply by $8.885766$ and round down in units of $10^{-6}$. The total error is less than $8\cdot10^{-6}$.

At $x=0.30,0.3025,0.305$ the three integers are $-829564,-829632,-829585$. By convexity the minimum is in $[0.30,0.305]$. On either half of this interval, extrapolate the secant on the other half to obtain a lower bound. The values at $0$ and $1/4$ give, in conjunction with Section~\ref{sec:periodic},
\begin{equation}\label{eq:gsharp}
 -0.830\le g\le1.848,\quad
 -0.803\le g(1/4)\le-0.802,\quad
 -0.028\le g(x)-g(1/4)\le2.651 .
\end{equation}
On an arc not crossing an integer take the maximum at an endpoint and the minimum at an endpoint unless the arc meets $[0.30,0.305]$, in which case use the global lower bound. Use the global bounds at a crossing. When a wrapped arc has length less than $0.30$, its minimum can also be bounded by the smaller endpoint value, since neither piece meets the minimum interval.

\subsection{Concentration near a quarter period}\label{sec:negsmall}

For the first estimate in \eqref{eq:three} we keep the eight choices of $k'$ separate. For each one our bounds will hold for every configuration of the other bits. Define
\[
 H_-(u)=C(u)-C(1/4)=\sum_{d\ge1}\frac{v_+(d)}{d^{3/2}}
                     \big(g(du)-g(1/4)\big).
\]
We may use $\exp(-tH_-)$ in the quotient. On each arc $I_j$ form bounds $D\ge d_j$ and $\ell_j\le H_-\le h_j$. The table specifies the partition on both sides of $1/4$, taken modulo one. The first two columns give the outer radius and the arc length in units of $1/N_0$. Each row begins at the preceding radius, starting at zero. The other columns give the respective cutoffs for $d$ in $D$ and $H_-$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Radius & Length & $K_D$ & $K_C$\\\midrule
500 &1&50000&500000\\
2000&2&40000&160000\\
16000&5&20000&50000\\
50000&20&6000&15000\\
100000&50&3000&10000\\
1000000&500&500&1000\\\bottomrule
\end{tabular}
\end{center}

Use \eqref{eq:gsharp} and the node bounds on the images under $-2d$ and $d$. At the three specified primes start with bit zero. At every other split prime bound the local factor $v(p^j)$ between $1$ and $2$ for $j\ge1$. At scale $W=2^{29}$ round $Wv(d)d^{-3/2}$ down by integer square roots, adding one for an upper bound. Use the endpoint appropriate to the sign of the kernel bound. Group the terms by the subset of $\{5,13,17\}$ dividing $d$. If this subset contains $e$ primes with prescribed bit one, multiply the corresponding sum by $2^{-e}$, rounding outwards in units of $1/(10^6W)$. Bound the omitted masses as in Section~\ref{sec:psigrid} using the maximal coefficients regardless of $k'$. The tail multipliers are $-0.830$ for the lower bound on $D$, and $-0.028,2.651$ for the lower and upper bounds on $H_-$. Round the results outwards in units of $1/(8\cdot10^6)$.

\paragraph{An interval extending to zero.}
For each $k'$ take the number $c$ in Table~\ref{tab:minus} and put $a=\min_{d_j<c}\ell_j$. We use the bound
\begin{equation}\label{eq:sepminus}
\begin{aligned}
 \ee^{ta}\int_0^1(D-c)\ee^{-tH_-}\diff u
 &\ge\sum_{d_j<c}|I_j|(d_j-c)\ee^{t(a-\ell_j)}\\
 &\quad+\sum_{\substack{d_j\ge c\\ h_j\le a}} |I_j|(d_j-c)\ee^{t(a-h_j)}.
\end{aligned}
\end{equation}
Each term on the right is nondecreasing in $t$ by the choice of $a$. The sum is strictly positive at $t=0.06^{-3}$ in all eight cases. Thus $F_-(r)\ge c$ for $0<r\le0.06$.

\paragraph{The range $0.06\le r\le0.30$.}
For $30\le i<150$ let $r$ range over $[i/500,(i+1)/500]$. Bound the weight on each arc between the minimum of $\exp(-h_j/r^3)$ and the maximum of $\exp(-\ell_j/r^3)$ over the two endpoints. In particular the endpoint depends on the sign of the bound for $H_-$. Multiplying by the arc length gives a box of weights as in \eqref{eq:weightmin}. Let $\rho_i$ be the minimum quotient for the rounded box. Table~\ref{tab:minus} records
\[
 S_{k'}=30000c+\sum_{i=30}^{149}\lfloor1000\rho_i\rfloor .
\]
The first term covers $0<r\le0.06$, giving a total lower bound $S_{k'}/500000$ up to $0.30$.

For both checks multiply all weights by $\ee^{-8}$, omitting the common factor $\ee^{ta}$ in \eqref{eq:sepminus}. Enclose $\exp(-n/Q)$ at $Q=1024$ by iterated multiplication at scale $10^{60}$, starting with Taylor bounds of degrees $13,14$ for $\exp(-1/Q)$. Truncating each term costs at most one unit, so the program subtracts $14$ units from the first sum and adds $15$ to the second. For an endpoint $r=i/500$ and an integer $m$ representing a bound in units of $1/(8\cdot10^6)$ the index before rounding is $8Q+16000m/i^3$. The indices are nonnegative. Round up for a lower weight and down for an upper weight. At and above $112Q$ use zero below and the last upper bound above. By \eqref{eq:weightmin} we start with the lower weights and raise them in increasing order of $d_j$ until the next $d_j$ is at least the current quotient. For each of the $960$ rounded quotients we also check the two adjacent inequalities as in Section~\ref{sec:positivecheck}, now with step $10^{-3}$. The program checks the eight values of $8\cdot10^6a$ in Table~\ref{tab:minus} directly.

\begin{table}[htbp]
\centering
\caption{Conditional bounds for the negative circle tilt. The last two columns refer to Section~\ref{sec:negmid}.}
\label{tab:minus}
\begin{tabular}{rrrrrr}
\toprule
$k'$ & $100c$ & $8\cdot10^6 a$ & $S_{k'}$ & $T_{k'}$ & $U_{k'}$\\\midrule
0 &169&24688&182002&$-22792$&15362596636522\\
1 &152&24025&149074&$-31276$&15107305183693\\
2 &164&24537&169957&$-26630$&15300327949103\\
3 &147&24136&135928&$-34975$&15030483383554\\
4 &166&24087&172525&$-25226$&15296639498066\\
5 &149&23897&139400&$-33113$&14871927260267\\
6 &161&24263&159020&$-29292$&15189875951841\\
7 &144&24114&124712&$-36801$&14608929879078\\
\bottomrule
\end{tabular}
\end{table}

Using $2.5198<s_0=2^{4/3}<2.5199$, take the smaller endpoint in the numerators and the larger in the denominators of $P_{k'}$. This gives
\[
 \E_{\rm split}\int_0^{0.30} F_-(r)\diff r
 \ge\sum_{k'=0}^7 P_{k'}\,\frac{S_{k'}}{500000}>0.335370 .
\]

\subsection{Averaging the other split primes}\label{sec:negmid}
In the range $0.30\le r\le1.35$, condition again on $k'$. Write $C^\circ,D^\circ$ for the functions obtained by setting all split bits at $p>17$ to zero. Write $w^\circ=\exp(-tC^\circ)$, allowing any positive normalization constant independent of $u$, and use $\langle f\rangle_\circ=\int fw^\circ/\int w^\circ$. We first bound the change from this fixed quotient to the original one.

\paragraph{Perturbation of the quotient.}
Put
\[
 X_1=\sum_{\substack{p>17\\p\equiv1\ (4)}}\xi_p p^{-3/2},
 \qquad \mu=\E X_1,\qquad
 \nu=\sum_{\substack{p>17\\p\equiv1\ (4)}}\PP(\xi_p=1)p^{-3}.
\]
These moments are independent of the conditioning. When a split bit changes from zero to one, the local mass $(1+x)/(1-x)$ changes to $1/(1-x)$, where $x=p^{-3/2}$. The relative loss is $x/(1+x)\le x$. The coefficients decrease termwise, so telescoping the products in Section~\ref{sec:psitails} gives
\[
 -1.1523X_1\le C^\circ-C\le 1.847229\cdot1.3882X_1,\qquad
 D^\circ-D\le9.13X_1.
\]
Indeed $-0.830\le g\le g_0<1.847229$ by Section~\ref{sec:positivecheck}, and $0.830\cdot1.3882<1.1523$. As $1.847229\cdot1.3882+1.1523<3.717$, we can multiply the weight ratio by a factor independent of the phase and use
\[
 R=\exp\{t(C^\circ-C+1.1523X_1)\},\qquad 1\le R\le\ee^{3.717tX_1}.
\]

\paragraph{A mean-square estimate for the change in $D$.}
Let $v^\circ$ correspond to $D^\circ$. For every $d$,
\[
 0\le v^\circ(d)-v(d)
 \le\sum_{\substack{p\mid d,\ p>17\\p\equiv1\ (4)}}\xi_p\,v^*(d/p).
\]
In fact, if $p^j\parallel d$, changing the bit at $p$ decreases its local factor by one. The remaining product is at most $v^*(d/p^j)\le v^*(d/p)$. Telescoping over $p$ proves the claim. After expanding $g(-2du)$ into cosines, the amplitudes of $D^\circ-D$ are nonnegative and bounded frequency by frequency by those of
\[
 \sum_{\substack{p>17\\p\equiv1\ (4)}}\xi_p p^{-3/2}D^*(pu).
\]
Indeed the terms with $d=pe$ on the left are bounded using the term of index $e$ in $D^*(pu)$, and all phases agree. Parseval and the triangle inequality give
$\|D^\circ-D\|_2\le\|D^*\|_2 X_1\le1.28X_1$.

For the actual weight $w=\exp(-tC)$ we have $\int w\ge1$ and $\int w^2\le\ee^{1.18t}\int w$. Combining Cauchy--Schwarz with the pointwise estimate above gives
\[
 \frac{\int(D^\circ-D)w}{\int w}\le A(t)X_1,\qquad
 A(t)=\min(9.13,1.28\ee^{0.59t}).
\]
For $h\le\langle D^\circ\rangle_\circ$, write $z_+=\max(z,0)$. We obtain
\begin{equation}\label{eq:pert}
 F_-(r)\ge h-A(t)X_1-
       \big(\ee^{3.717tX_1}-1\big)\langle(h-D^\circ)_+\rangle_\circ .
\end{equation}
Indeed, $F_-=\langle DR\rangle_\circ/\langle R\rangle_\circ$. After applying the bound for the weighted change in $D$, the remaining difference from $h$ is
\[
 \frac{\langle D^\circ-h\rangle_\circ+
             \langle(D^\circ-h)(R-1)\rangle_\circ}{\langle R\rangle_\circ}.
\]
The first term of the numerator is nonnegative. In the second term use $0\le R-1\le\ee^{3.717tX_1}-1$ and retain only the negative part. The resulting lower bound is nonpositive, so division by $\langle R\rangle_\circ\ge1$ preserves it.

\paragraph{Averaging the two losses.}
With $\PP(\xi_p=1)=s_0/(p+s_0)$ one has
\[
 \mu<0.00149,\qquad \nu<0.00000610 .
\]
For the finite sums use $s_0<2.52$ through $5000$ and for the tails use respectively $1.68\cdot5000^{-3/2}$ and $0.84\cdot5000^{-3}$ by integral comparison. For $u=3.717t$ and $p\ge29$ we have $up^{-3/2}<0.9$. Independence and $\log(1+x)\le x$ give
\[
 \log\E\ee^{uX_1}\le \mu u+0.7\nu u^2\le
 Y(t):=0.00149u+0.7\cdot0.00000610u^2<0.291 .
\]
The inequality $\ee^x-1\le x+0.7x^2$ for $0\le x\le0.9$ follows by summing a geometric majorant from the cubic term. For $0\le y\le0.291$ we similarly have
$\ee^y-1\le y+y^2/(2(1-y/3))\le y+0.56y^2$. To keep track of the variation of the negative part in \eqref{eq:pert}, let $R_i=[i/200,(i+1)/200]$, $60\le i<270$, and put
\begin{equation}\label{eq:costminus}
 J_i=\left\lceil10^{12}\int_{R_i}
       \big(Y(r^{-3})+0.56Y(r^{-3})^2\big)\diff r\right\rceil .
\end{equation}
Then $\int_{R_i}(\E\ee^{3.717tX_1}-1)\diff r\le10^{-12}J_i$. These integers are computed exactly by expanding the polynomial and using
\[
 \int_{R_i}r^{-3j}\diff r=
 \frac{(200/i)^{3j-1}-(200/(i+1))^{3j-1}}{3j-1}
 \quad(1\le j\le4).
\]
For the other loss use the values of $A(r^{-3})$ at the left endpoints. Upper bounds on the five intervals with consecutive endpoints
$0.30,0.70,0.80,0.90,1,1.35$
are $9.13,7.15,4.06,2.88,2.32$, respectively. Thus
\[
 \int_{0.30}^{1.35} A(r^{-3})\diff r\le
 0.40\cdot9.13+0.10(7.15+4.06+2.88)+0.35\cdot2.32=5.873.
\]

\paragraph{A mean-square bound for the omitted divisor terms.}
Let $D_0$ be $D^\circ$ restricted to $d\le1024$ in the series in $g$. Collecting equal frequencies before applying Parseval yields
\begin{equation}\label{eq:tailD}
 \|D^\circ-D_0\|_2^2
 \le\frac12\sum_{n\le10^6}\frac1{n^3}
       \left(\sum_{\substack{d\mid n\\d>1024}}v^*(d)\right)^2
       +\frac{18}{10^6}
 <(0.006)^2 .
\end{equation}
The tail uses the bound $6/n$ for $b_n$. For the finite sum the program adds $2v^*(d)$ to each multiple of $d$, squares the resulting integer at $n$ and divides by $8n^3$. Rounding the individual summands upwards in units of $10^{-16}$ and including the tail gives $331017210028$ units. The two moment bounds above are computed at the same scale with upper integers $14886789885559$ and $60972915995$.

\paragraph{A lower bound and a bound for the negative part.}
Partition the period into $N_1=100000$ equal arcs $I_j$. To work with nonnegative summands put
\[
 C_0(u)=\sum_{d\ge1}v_+^\circ(d)d^{-3/2}\big(g(du)+0.830\big),
\]
where $v_+^\circ$ uses the same bits as $C^\circ$. On each arc bound $C_0$ below and above by $l_j,b_j'$ and $D_0$ below by $d_j$. Compute the first two bounds through $d=16384$, charging the omitted mass only to the upper bound with multiplier $2.678$. Use the node bounds of \eqref{eq:gsharp} on both sets of images, with coefficient scale $10^8$ and the same grouping by divisors as in Section~\ref{sec:negsmall}. Keep the dyadic factors $2^{-e}$ exactly. Round $l_j,b_j'$ outwards to multiples of $10^{-6}$ and $d_j$ down to multiples of $10^{-3}$. Put $\ell=\min_j l_j$. Then $w^\circ=\exp(-t(C_0-\ell))\le1$ is an admissible normalization.

For $60\le i<270$ and $r\in[i/200,(i+1)/200]$ compute integers $a_j^-,a_j^+$ with
\[
 10^{-6}a_j^-\le \exp\big(-(200/i)^3(b_j'-\ell)\big)
 \le w^\circ(u)\le \exp\big(-(200/(i+1))^3(l_j-\ell)\big)
 \le10^{-6}a_j^+\quad(u\in I_j).
\]
Use indices at scale $Q=2000$ and enclose $\exp(-1/Q)$ by Taylor polynomials of degrees $3,2$ from below and above. Iterate the product with outward rounding at scale $10^{18}$, then round outwards at $10^6$. At indices at least $24Q$ use $0,1$ as the two integers. Set $Z_i=\sum_j a_j^->0$. With $d_j'=1000d_j$ choose integers $q_i,e_i$ satisfying
\[
 \begin{aligned}
 \sum_j(d_j'-q_i)_+a_j^-&\ge A_i:=\sum_j(q_i-d_j')_+a_j^+,\\
 e_i&=\left\lceil6\sqrt{10^6N_1/Z_i}\right\rceil .
 \end{aligned}
\]
For the first test start with $q_i=0$. Use $a_j^+$ when $d_j'<q_i$ and $a_j^-$ otherwise, and replace $q_i$ by the floor of the resulting weighted mean of the $d_j'$. Stop when this leaves $q_i$ unchanged. The displayed inequality, checked directly, certifies $\langle D_0\rangle_\circ\ge q_i/1000$ by integrating on the arcs.

\paragraph{Centering the error in the weighted mean.}
Set $E=D^\circ-D_0$, $v^\circ=w^\circ/\int w^\circ$ and $B_i=\sum_j(a_j^+)^2$. Every omitted harmonic has mean zero. Hence $\int E=0$ and we may subtract $1$ from $v^\circ$ before applying Cauchy--Schwarz. Since $\int w^\circ\ge Z_i/(10^6N_1)$ and $\int (w^\circ)^2\le B_i/(10^{12}N_1)$, \eqref{eq:tailD} gives
\[
 |\langle E\rangle_\circ|
 =\left|\int E(v^\circ-1)\right|
 \le 0.006\sqrt{\int (v^\circ)^2-1}
 \le 0.006\sqrt{N_1 B_i/Z_i^2-1}.
\]
Also $(w^\circ)^2\le w^\circ\le1$ and
\[
 \langle E^2\rangle_\circ
 \le \frac{\|E\|_2^2}{\int w^\circ}
 \le (0.006)^2\frac{10^6N_1}{Z_i}\le (e_i/1000)^2 .
\]
Using the better of the two bounds for $|\langle E\rangle_\circ|$, we take
\[
 \widetilde e_i=\min\left\{e_i,1+\left\lfloor6\sqrt{N_1 B_i/Z_i^2-1}\right\rfloor\right\},
 \qquad h_i=\frac{q_i-\widetilde e_i}{1000}\le\langle D^\circ\rangle_\circ .
\]
For the negative part in \eqref{eq:pert} the subtraction in $h_i$ is useful. Indeed,
\[
 (h_i-D^\circ)_+\le(q_i/1000-D_0)_++(|E|-\widetilde e_i/1000)_+ .
\]
The mean of the first term is at most $A_i/(1000Z_i)$ by the arc bounds. For the second apply $(x-a)_+\le\min(x,x^2/(4a))$ for $x\ge0$, $a>0$. We find
\[
 1000\langle(h_i-D^\circ)_+\rangle_\circ\le u_i,\qquad
 u_i=\left\lceil\frac{A_i}{Z_i}+
  \min\left\{e_i,\frac{e_i^2}{4\widetilde e_i}\right\}\right\rceil .
\]

\paragraph{Summing the conditional bounds.}
The last two columns of Table~\ref{tab:minus} are
\[
 T_{k'}=\sum_{i=60}^{269}(q_i-\widetilde e_i),\qquad
 U_{k'}=\sum_{i=60}^{269}u_iJ_i .
\]
On each $R_i$, insert $h_i$ in \eqref{eq:pert} and use \eqref{eq:costminus}. The unfixed bits have the same law under each conditioning. Integrating and averaging over them gives
\begin{equation}\label{eq:condmiddle}
 \E_{\rm split}\!\left[\int_{0.30}^{1.35}F_-(r)\diff r\,\bigg|\,k'\right]
 \ge \frac{T_{k'}}{200000}-\frac{U_{k'}}{10^{15}}-0.00149\cdot5.873 .
\end{equation}
Here $200000=200\cdot1000$ comes from the interval lengths and the units of $h_i$. The factor $10^{15}$ comes from the two scales $10^3$ and $10^{12}$ in the bound for the negative part and in $J_i$.

All $T_{k'}$ are negative and $U_{k'}$ are positive. Using $2.5199$ in the numerators of $P_{k'}$ and $2.5198$ in the denominators gives
\[
 \sum_{k'=0}^7P_{k'}\,\frac{T_{k'}}{200000}>-0.132714,\qquad
 \sum_{k'=0}^7P_{k'}\,\frac{U_{k'}}{10^{15}}<0.015249.
\]
Since $\sum P_{k'}=1$, the remaining term in \eqref{eq:condmiddle} is charged just once. Thus
\[
 \E_{\rm split}\int_{0.30}^{1.35} F_-(r)\diff r
 >-0.132714-0.015249-0.00149\cdot5.873=-0.15671377,
\]
which proves the middle estimate in \eqref{eq:three}.

The sign also persists for each of the eight patterns. Combining \eqref{eq:condmiddle} with the small interval and \eqref{eq:twotails} gives
\[
 \begin{aligned}
 \E_{\rm split}\!\left[\int_0^\infty F_-(r)\diff r\,\bigg|\, k'\right]
 &>\frac{S_{k'}}{500000}+\frac{T_{k'}}{200000}
           -\frac{U_{k'}}{10^{15}}-0.00149\cdot5.873-0.00704\\
 &>0.035019 .
 \end{aligned}
\]
The smallest lower bound occurs at $k'=7$. This conclusion still averages over the split primes greater than $17$.

\paragraph{Arithmetic checks.}
The program uses arbitrary-precision integers for the exponential recurrences, the rational comparisons at the final averaging step and the large sums of Section~\ref{sec:negsmall}. In the shorter loops we use binary64 for integers and exact dyadic fractions. For instance the absolute sum for $D$ on a small arc is bounded in its working units by
$1.849\cdot10^6(4.937\cdot2^{29}+50000+8)<2^{53}$.
For the middle arcs, even multiplying by $8$ to clear the dyadic denominators gives a bound $8\cdot1.849\cdot10^6(4.937\cdot10^8+1024)<2^{53}$.
The corresponding bounds for the circle sums are smaller, using $2.679$ and $1.3882$ in place of $1.849$ and $4.937$. In the middle quotient test the absolute sum is at most $13700\cdot10^6N_1<2^{53}$. For division of such integers with rounding to an integer, a nonintegral exact quotient has distance at least the reciprocal of the denominator from the nearest integer. Correct rounding in binary64 has smaller absolute error since the numerator is less than $2^{53}$ in absolute value. The doubled divisor numerators in the tail sieve are at most $12\sqrt n\le12000$ by $b_n\le6/n$. Integer square roots are verified by squaring. The program checks the inequality defining $q_i$ and both inequalities $(e_i-1)^2Z_i<36\cdot10^6N_1\le e_i^2Z_i$ by multiplication. For $B_i$ we check $0\le a_j^+\le10^6$ and sum their squares in groups of at most $1024$. Each group contributes at most $1024\cdot10^{12}<2^{53}$. We combine these sums as arbitrary-precision integers. The integer square root for $\widetilde e_i$ and the two comparisons for the ceiling defining $u_i$ are checked using the same arithmetic.

\begin{proof}[Completion of the proof of Theorem~\ref{th:ld}]
By \eqref{eq:three},
\[
 \E_{\rm split}\int_0^\infty F_-(r)\diff r
 >0.335370-0.15671377-0.00704=0.17161623.
\]
By \eqref{eq:minusintegral} and \eqref{eq:factor} we conclude that
\[
 \Psi(1,-1)>0.4415331992736\cdot0.17161623>0.0757 .
\]
Both coefficients are strictly positive. By homogeneity following \eqref{eq:Psi} and the asymptotic \eqref{eq:ratioLD}, for either sign of $\lambda_\C^*$ we have
\[
 \log\frac{p_{\D\C}(M)}{p_\D(M)p_\C(M)}
 \sim Mq\,\lambda_\D^*|\lambda_\C^*|^{1/3}
              \Psi(1,\sg_\C).
\]
Since $Mq\to\infty$ and $\operatorname{sgn}\lambda_\D^*=\sg_\D$, this proves \eqref{eq:ratioSign} for all four sign pairs.
\end{proof}

\section{Small prime factors and simultaneous signs}\label{sec:sim}
Call an odd prime split if it is $1\bmod4$ and inert if it is $3\bmod4$. Following the idea of Corr\'adi and K\'atai \cite{CK}, we form many squarefree products from a small set of primes. The number of primes controls the field degree in the frequency estimate. To prescribe the two signs separately we use the parity of the harmonics and the vanishing of $r(mk^2)$ when the squarefree part $m$ has an inert prime factor.

\begin{lemma}\label{lem:force}
For each $T$ let $\mathcal B_\D,\mathcal B_\C$ be two nonempty sets of distinct squarefree integers. Each member of $\mathcal B_\D$ has an inert prime divisor, and every member of $\mathcal B_\C$ has only split prime divisors. Suppose all their prime factors belong to a set of at most $(L-L^{3/5})/\log 2$ primes. Write
\[
 d=|\mathcal B_\D|+|\mathcal B_\C|,\quad
 W_i^*=\sum_{m\in\mathcal B_i}w_i(m),\quad N=\lfloor\ee^{20d}\rfloor .
\]
Suppose that $d\le\exp(L^{0.38})$, that each selected integer is at most $N$, and that both $W_i^*$ tend to infinity as $T\to\infty$. Along every such family, for all sufficiently large $T$ and the interval in \eqref{eq:window},
\[
 \PP_I\left(\sg_i F_i(x)>\frac{\kappa_i}{4}W_i^*
                \text{ for } i=\D,\C\right)\ge 2^{-d-2}.
\]
\end{lemma}
\begin{proof}
Use the nonnegative weight
\[
 W(t)=\prod_{i=\D,\C}\prod_{m\in\mathcal B_i}
       (1+\sg_i\cos(2\pi\ell_i\sqrt m\,t+\beta_i)).
\]
Its supremum and the sum of absolute Fourier coefficients are at most $2^d$. For each of $1,S_{i,N},S_{i,N}^2$ multiplied by $W$, the $t$-average agrees with the corresponding torus integral up to $H^{-1+o(1)}$. To see this, put $r$ equal to the number of allowed primes. Any frequency lies in a field generated by their square roots and at most two additional radicals. Its degree is at most $2^{r+2}$, and all conjugates are bounded by $2(d+2)\sqrt N$. The norm argument of \eqref{eq:norm} bounds the logarithm of the inverse of any nonzero frequency by
\[
 O(2^r d)\ll(\log H)\exp(-L^{3/5}+L^{0.38})=o(\log H).
\]
In particular $20d=o(\log H)$, so eventually $N\le T^2$. The sum of absolute Fourier coefficients is at most $2^d(1+\sum_i\sum_{n\le N}\kappa_i w_i(n))^2=\exp(O(d))=H^{o(1)}$. The zero frequencies agree by the same linear independence as in Section~\ref{sec:transfer}.

On the torus the density $W$ is a product of functions of the separate variables $U_m$, each of mean one. Under this law the coordinates remain independent. A divisor coordinate selected by the weight has an inert prime factor, so all its circle coefficients vanish. A selected circle coordinate has weight of frequency one, orthogonal to every divisor harmonic, whose frequency is even. For the selected problem itself, only the $k=1$ term contributes to the mean, since $m\le N$. Thus
\[
 \E_W Y_{i,N}=\sg_i\kappa_i W_i^*/2,\qquad
 \Var_W Y_{i,N}\ll\sum_{m\in\sfq_i}w_i(m)^2\ll1 .
\]
Here the variance bound follows from the uniform bound for $G_{i,K}$ and summability of $d(m)^2m^{-3/2}$. The two identities transfer, with errors $o(1)$, to $S_{i,N}$ under $W(t)\diff t/(H\E_t W)$. Indeed $\E_t W=1+H^{-1+o(1)}$ and the means are $O(d)=H^{o(1)}$.

The mean square cost of replacing $S_{i,N}(t)$ by $F_i(t^2)$ under the latter law is
\[
 \ll 2^d\left(d^3\ee^{-10d}+H^{-\eta/(4+\eta)}+T^{-1/2}\right)=o(1)
\]
by Lemma~\ref{lem:tail} with $\epsilon=1/3$, weakening $T^{-2/3}$ to $T^{-1/2}$. Here $d\to\infty$ since the individual weights are bounded and $W_i^*\to\infty$, and $d=o(\log H)$ by hypothesis. Chebyshev's inequality and the union bound give both required inequalities on a set of weighted probability $1-o(1)$, since both $W_i^*$ tend to infinity. Using $W\le2^d$ gives ordinary $t$-probability at least $(1-o(1))2^{-d}$. The density ratio for $x=t^2$ is at least $1/2$, proving the claim.
\end{proof}

\subsection{A supply of smooth squarefree integers}
\begin{lemma}\label{lem:smooth}
Fix $0<\delta\le1/2$. For each $i$ and large $M$, there are $\gg_\delta M$ squarefree $m\le M^2$ having the prime restrictions for $\mathcal B_i$ in Lemma~\ref{lem:force}, with every prime factor at most $M^\delta$, such that
\[
 w_i(m)\ge M^{-3/4}(\log M)^{a_i}.
\]
\end{lemma}
\begin{proof}
Write $Y=M(\log M)^{1-z_i}$. It suffices to have $y_i(m)\le Y$. Fix an integer $k>4/\delta$ and put
\[
 b=(1-2\delta/3)/k,\qquad c=(1-\delta/2)/k .
\]
Let $Q$ be a product of $k$ distinct split primes in $(Y^b,Y^c]$. Choose a fixed $0<\gamma_0<\min(b,\delta/(32s_0))$. Let $r$ be squarefree, $r\le Y^{\delta/8}$, using primes $\le Y^{\gamma_0}$, excluding $3$ for $\D$ and allowing only split primes for $\C$. Put $u=3r$ for $\D$ and $u=r$ for $\C$. Denote by $\omega(r)$ the number of distinct prime factors and put
\[
 Z=\frac{Y s_0^{\omega(r)}}{uQ}.
\]
Since $\omega(r)!\le r\le Y^{\delta/8}$, we have $s_0^{\omega(r)}\le Y^{o(1)}$ uniformly. The bounds $Y^{1-2\delta/3}<Q\le Y^{1-\delta/2}$ imply
\[
 Y^{3\delta/8}/3\le Z\le Y^{2\delta/3+o(1)} .
\]
Choose a split prime $q\in(Z/2,Z]$. For $m=uQq$ we have $A_i(m)^{4/3}\ge s_0^{\omega(r)}$, so $y_i(m)\le Y$ and $m\le Y^{1+o(1)}$. Since $c<\delta/4<3\delta/8$, we have $Y^c<q\le M^\delta$ for all large $M$. Thus $q$ is recovered as the largest prime factor of $m$, and the primes in $(Y^b,Y^c]$ recover $Q$. What remains is $r$ or $3r$ according to $i$.
By the prime number theorem in progressions modulo $4$ the number of choices is
\[
 \gg_\delta\frac{Y}{\log Y}
    \sum_Q\frac1Q\sum_r\frac{s_0^{\omega(r)}}r .
\]
The first sum tends to $(\tfrac12\log(c/b))^k/k!>0$ by Mertens' formula in progressions, since the repeated-prime terms are negligible. Without the size cutoff on $r$, the second sum is a product $\prod_p(1+s_0/p)\asymp_\delta(\log Y)^{z_i}$ over the allowed small primes. Under the corresponding probability weights,
\[
 \E\log r=\sum_p\frac{s_0\log p}{p+s_0}
  \le (s_0+o(1))\gamma_0\log Y<\frac{\delta}{16}\log Y .
\]
Markov's inequality shows that restricting to $r\le Y^{\delta/8}$ preserves at least half of this product. The result follows since $Y(\log Y)^{z_i-1}\sim M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:more}]
If necessary add the missing coordinate with any fixed positive threshold. Take $\delta=\min(1/2,1/(2A))$. Apply Lemma~\ref{lem:smooth} with $M$ replaced by $M'=C_0M$ for a sufficiently large fixed $C_0$. Take $\lfloor c_\delta M'\rfloor$ admissible integers for each set, with $c_\delta>0$ sufficiently small and fixed. Then $W_i^*\gg_\delta V_i(M')$ and $\kappa_i W_i^*/4>v_i V_i(M)$ by the choice of $C_0$. All primes are at most $(M')^\delta\ll\sqrt L$. The rank restriction in Lemma~\ref{lem:force} follows even by counting all integers up to this bound. The other size conditions follow from $d\asymp M\le L^A$ and $m\le(M')^2$. The conclusion is $2^{-d-2}\ge\exp(-CM)$ for a fixed $C$.
\end{proof}

\subsection{The exponential scale}
\begin{proof}[Proof of Theorem~\ref{th:CK}]
Fix $\rho,\epsilon,\tau$ as in the theorem. To obtain many large coefficients with few prime divisors, we first weight the products by a factor $\alpha^{\omega(m)}$ and then recover the original weights on a short interval of values of $\omega(m)$. Choose a fixed $\alpha\in(\alpha_0,1)$ such that $\alpha B_\D<\alpha_0B_\D+\tau/3$. Set
\[
 k=\left\lfloor\frac{L-L^{3/5}}{\log 2}\right\rfloor,\qquad
 h=\left\lceil(\alpha_0B_\D+2\tau/3)U\right\rceil .
\]
Take the first $\lfloor\rho k\rfloor$ split primes and the first $k-\lfloor\rho k\rfloor$ inert primes. Write $\mathcal P$ for their union and $\mathcal P_+$ for its split part. We use \emph{all} squarefree products of at most $h$ primes of $\mathcal P$. Put those containing an inert prime in $\mathcal B_\D$ and all the others in $\mathcal B_\C$.

For $\mathcal S=\mathcal P$ or $\mathcal P_+$, define
\[
 Z_\alpha(\mathcal S)=\prod_{p\in\mathcal S}(1+2\alpha p^{-3/4}).
\]
The $n$th prime in either odd residue class modulo $4$ is $\sim2n\log n$. Partial summation over the first $n$ primes in that class, together with $\sum_p p^{-3/2}<\infty$, gives
\[
 \sum_p\log(1+2\alpha p^{-3/4})
 \sim\frac{4\alpha(2n\log n)^{1/4}}{\log n}.
\]
For $n\sim\gamma k$ with fixed $\gamma>0$ this is $(\alpha B_0\gamma^{1/4}+o(1))U$. Consequently
\[
 \log Z_\alpha(\mathcal P)=(\alpha B_\D+o(1))U,\qquad
 \log Z_\alpha(\mathcal P_+)=(\alpha B_\C+o(1))U .
\]

On the unrestricted squarefree products from $\mathcal S$ give $m$ probability $(2\alpha)^{\omega(m)}m^{-3/4}/Z_\alpha(\mathcal S)$. Under this law $\omega(m)$ is a sum of independent Bernoulli variables with
\[
 \mu_{\mathcal S}=\E_\alpha\omega(m)=\sum_{p\in\mathcal S}\frac{2\alpha}{p^{3/4}+2\alpha}
   =\log Z_\alpha(\mathcal S)+O(1),\qquad
 \Var_\alpha\omega(m)\le\mu_{\mathcal S}.
\]
By Chebyshev's inequality the band $|\omega(m)-\mu_{\mathcal S}|\le U^{2/3}$ carries probability $1-o(1)$. Since $\alpha B_\C\le\alpha B_\D<\alpha_0B_\D+\tau/3$, every product in this band has at most $h$ factors for large $T$. In the case $\mathcal S=\mathcal P$ we must remove the products with no inert prime. Their total probability is
\[
 \frac{Z_\alpha(\mathcal P_+)}{Z_\alpha(\mathcal P)}
 =\exp\big((-\alpha(B_\D-B_\C)+o(1))U\big)=o(1).
\]

On the retained part of the band, $\alpha^{-\omega(m)}\ge\alpha^{-\mu_{\mathcal S}+U^{2/3}}$. For $\mathcal S=\mathcal P$ take $i=\D$ and for $\mathcal S=\mathcal P_+$ take $i=\C$. Since $d(m)=2^{\omega(m)}$ and $r(m)=4\cdot2^{\omega(m)}$ on the pure split products, we obtain, with $\gamma_\D=1$ and $\gamma_\C=4$,
\begin{align*}
 W_i^*&\ge (1-o(1))\gamma_i Z_\alpha(\mathcal S)
                       \alpha^{-\mu_{\mathcal S}+U^{2/3}},\\
 \log W_i^*&\ge\big(\alpha(1-\log\alpha) B_i+o(1)\big)U .
\end{align*}
For both $i$ we have $f(\alpha)B_i>f(\alpha_0)B_i=B_i-\epsilon B_i/B_\D\ge B_i-\epsilon$. Thus $\kappa_i W_i^*/4>\exp((B_i-\epsilon)U)$ for large $T$.

The band was used only to estimate the weight. Each prime occurs individually in the selected sets, so $d\ge k$. Every selected product satisfies $\log m\ll h\log L=o(k)$, hence $m\le\lfloor\ee^{20d}\rfloor$. Taking $x=h/k<1$ gives
\[
 x^h d=x^h\sum_{j=0}^{h}\binom{k}{j}\le(1+x)^k\le\ee^h .
\]
Since $\log(k/h)=(3/4+o(1))\log L$, we have
\[
 \log d\le h\log(\ee k/h)
 \le\big(\tfrac34(\alpha_0B_\D+2\tau/3)+o(1)\big)U\log L .
\]
In particular $d\le\exp(L^{0.38})$, and for all sufficiently large $T$,
\[
 (d+2)\log 2\le\exp\!\left(\tfrac34(\alpha_0B_\D+\tau)U\log L\right).
\]
Lemma~\ref{lem:force} now gives the stated lower bound.
\end{proof}

\clearpage
\appendix
\renewcommand{\sectionmark}[1]{\markboth{Appendix \thesection}{}}
\section{Finite verification of the constants}\label{sec:cert}
\begingroup
Compiling in a clean directory writes three Python files and two JavaScript files. Use Python 3.9 or later with assertions enabled and Node.js 22 or later. No third-party modules are required. Run the following commands, substituting the actual source name in the second command if necessary.
\begin{verbatim}
python DC_Grid.py
python DC_Check.py Divisor_Circle_Signs.tex
python DC_Psi.py
node DC_Negative.cjs
node DC_Interaction.cjs
\end{verbatim}
The first two programs verify Theorem~\ref{th:sharp}. The third checks the analytic constants and the discrete sums in \eqref{eq:mixed}. The fourth computes the eight rows of Table~\ref{tab:minus}, verifies the $960$ small-interval quotients and the $1680$ middle-interval bounds, and evaluates the negative tail bound. The fifth checks the mixed moment and the probability averages from Table~\ref{tab:minus}. It also evaluates the positive tail bound, the $30$ estimates in \eqref{eq:smallplus} and the adjacent comparisons on the $290$ remaining intervals. No program is executed by \LaTeX. Use a clean directory to ensure that previously extracted files are not reused.

\subsection{The two grids for each problem}
In \eqref{eq:grid} take $K_0=2^{17}$ and, for each class $a$, take $j_0=0$ followed by all integers from $J_a$ to $90$. Put
\[
 r^{(l)}=\frac{5^{j_l}-4^{j_l}}{5^{j_l}+4^{j_l}},\qquad
 g_l=(j_l-j_{l-1})\log(5/4).
\]
The first two numerical columns give $J_a$. The last two give integers $E_a$ for which $D_a\ge E_a/10^{18}$.
\[
\begin{array}{crrrr}
 \toprule
 i&J_0&J_1&E_0&E_1\\
 \midrule
 \D&24&23&13132783755123183414&8852376390553348429\\
 \C&11&9&2676753100136115239&2413903767932753900\\
 \bottomrule
\end{array}
\]
Here is the full specification of the rational increments $q_l$. Put $s^+=25198421/10^7>s_0$ and $W=10^{18}$. Replace $s_0$ by $s^+$ in the unconditioned local factors of $\bar h_i^{(a)}(k)$, leaving the factor at $p_i^\circ$ fixed. Denote the resulting lower bound by $h_k^-$. Set
\[
 z_k=\left\lfloor\frac{W^2h_k^-}{k(1+\lfloor\sqrt{kW^2}\rfloor)}\right\rfloor,
 \qquad P(r)=W^{-1}\sum_{k=1}^{K_0}z_kr^k .
\]
Every coefficient of $P$ is at most its counterpart in $Q$. Hence each increment of $P$ is a lower bound for the same increment of $Q$. For each $r=r^{(l)}$, start with $L=U=0$ and, for $k=K_0,\ldots,1$, perform
\[
  L\gets\lfloor r(L+z_k)\rfloor,\qquad U\gets\lceil r(U+z_k)\rceil .
\]
The final values $L_l,U_l$ enclose $WP(r^{(l)})$. With $U_0=0$ define
\[
 n_l=\left\lfloor10^{10}(L_l-U_{l-1})/W\right\rfloor,\qquad
 q_l=n_l/10^{10}.
\]
The program \texttt{DC\_Grid.py} checks $n_l>0$ and strict decrease of $n_l/(j_l-j_{l-1})$ in each of the four lists. Their lengths are $67,68,80,82$. With $\ell^+=0.223143552>\log(5/4)$ the table entries are
\[
 E_a=\sum_l\left\lfloor W
 \left(\frac{q_l^4}{(j_l-j_{l-1})\ell^+}\right)^{1/3}\right\rfloor .
\]
All roots here are evaluated by integer comparisons.

Since $E_0>E_1$, the weighted lower bound decreases if $s_0$ in the probability $\pi_1$ is increased to $s^+$. With $p=p_i^\circ$, direct rational comparison gives
\[
 D\ge\frac{p E_0+s^+E_1}{(p+s^+)W}>\frac{B_i'}{10^8},
 \qquad
 \begin{array}{crrr}
 \toprule
 i&c_{i,0}&B_i'&c_i^*\\ \midrule
 \D&0.13442658&1074642811&0.593247\\
 \C&2.15581856&258867428&2.311848\\ \bottomrule
 \end{array}
\]
Here $c_{i,0}$ is a lower bound for $c_i$. The next subsection proves
\[
 \log(c_i/c_{i,0})>\eta_i,\qquad
 \eta_\D=0.000183886,\qquad \eta_\C=0.000193929 .
\]
Hence $c_i>(1+\eta_i)c_{i,0}$. With $\delta=10^{-5}$, $C_\D=4$ and $C_\C=16$, direct rational comparison gives
\[
 (1-\delta)C_i\left((1+\eta_i)c_{i,0}\frac{B_i'}{10^8}\right)^3
 >(3.14159265358980)^4(c_i^*+10^{-7})^4 .
\]
Since $C_i=(2\pi\kappa_i)^4$, this proves the strict margins used after \eqref{eq:profit}.

\paragraph{Comparison with a single grid.}
If the two classes are combined before choosing the levels, use $\bar h_i(k)$ in place of its conditional mean and take the first positive index to be $23$ for $\D$ and $10$ for $\C$. The same recurrence gives $E=10693463211478874945$ and $2587629570420387316$, respectively. With $D>10.69346321$ and $D>2.58762957$ the preceding fourth-power comparison gives admissible thresholds $0.591045$ and $2.311101$. Thus the separate allocation improves both constants even with the same mesh and harmonic cutoff.

\subsection{Counting constants and a second computation}
In \eqref{eq:cd}--\eqref{eq:cc} keep the primes $p\le P_0=50000$. For larger primes the logarithm of each local factor is at least $-5/p^2$. For the divisor and split factors this follows from
\[
 \log(1+s_0/p)+s_0\log(1-1/p)
 \ge-\frac{s_0^2}{2p^2}-\frac{s_0}{2p^2(1-1/p)} .
\]
For inert circle factors use $z_\C\log(1-1/p^2)$. Every prime above $P_0$ lies in one of the progressions $a+6j$ with $a\in\{50003,50005\}$ and $j\ge0$. By convexity, $x^{-2}$ at a midpoint is at most its average on the interval. Applying this to intervals of length $6$ gives
\[
 \sum_{p>P_0}\frac1{p^2}\le
 \sum_{a\in\{50003,50005\}}\sum_{j\ge0}\frac1{(a+6j)^2}
 \le\frac16\sum_{a\in\{50003,50005\}}\int_{a-3}^\infty\frac{\diff x}{x^2}
 <\frac1{3P_0}.
\]
Thus it suffices to deduct $5/(3P_0)$ from the truncated logarithm. Bound $\log\Gamma(z)$ above by the recurrence up to $w=z+16$ and
\[
 \log\Gamma(w)<(w-\tfrac12)\log w-w+\tfrac12\log(2\pi)+1/(12w).
\]
Machin's identity gives bounds for $\pi$. For logarithms reduce to $1\le x\le2$ by powers of two and use the first $40$ terms of $2\operatorname{arctanh}((x-1)/(x+1))$. The omitted tail is at most $2\cdot3^{-81}/(81(1-3^{-2}))<10^{-26}$. With outward rounding this gives $\log c_i>\log c_{i,0}+\eta_i$ in both cases.

\paragraph{A second verification.}
The program \texttt{DC\_Check.py} checks the two tables against the source, recomputes the conditional coefficients with scale $10^{22}$ and verifies each of the $297$ proposed increments by a different recurrence. For consecutive levels $r_0<r$ it computes lower bounds for $d_k=r^k-r_0^k$ from
\[
 d_0=0,\qquad d_k=r d_{k-1}+(r-r_0)r_0^{k-1}.
\]
Both terms are nonnegative and are rounded down separately. This check uses the same proposed $q_l$ as the first program. It compares them with lower bounds obtained without subtracting two rounded polynomial values.

For the counting constants the second computation takes all primes through $150000$ and deducts $5/150000$ for the tail. It also uses a different upper bound for $\Gamma(z)$. Let $n=40000$, $k=\lceil z\rceil$ and $(x)_j=\prod_{h=0}^{j-1}(x+h)$. For a gamma variable $X$ of shape $n$ and scale one, the moment inequality $\E X^z\le(\E X^k)^{z/k}$ gives
\[
 \Gamma(z)=\Gamma(n)\frac{\E X^z}{(z)_n}
 \le \Gamma(n)\frac{(n)_k^{z/k}}{(z)_n}.
\]
For the logarithms the script evaluates $24$ terms of the same series by Horner's rule with directed rounding at scale $10^{20}$. The tail is less than $2\cdot3^{-49}/(49(1-3^{-2}))<10^{-20}$. This second computation again gives $\log(c_i/c_{i,0})>\eta_i$ for each $i$. Both programs check the strict fourth-power inequalities with the same margins.

\endgroup
\phantomsection

\end{document}